\documentclass[11pt,oneside]{article}

\usepackage[paperwidth=7.4in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Quantum Tensor Isotopy Undecidability, Noncommutative Tensor Rank Dichotomies, and the Mk(C)-to-II1-Factor Melting Phase Transition},
  pdfauthor={David Ganz}
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Ttor}{\mathbb{T}}
\newcommand{\calA}{\mathcal{A}}

\newcommand{\calC}{\mathcal{C}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}

\newcommand{\calS}{\mathcal{S}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\RvN}{\mathcal{R}_{\mathrm{vN}}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\QAut}{\mathrm{QAut}}
\newcommand{\Iso}{\mathrm{Iso}}
\newcommand{\Isot}{\mathrm{Isot}}
\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\rk}{\mathrm{rank}}
\newcommand{\minrk}{\mathrm{minrank}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\QTI}{\mathrm{QTI}}
\newcommand{\LU}{\mathrm{LU}}
\newcommand{\SLOCC}{\mathrm{SLOCC}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\PP}{\mathsf{P}}
\newcommand{\RE}{\mathsf{RE}}

\newcommand{\ER}{\exists\mathbb{R}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}

\allowdisplaybreaks
\title{\Large\bfseries Quantum Tensor Isotopy Undecidability,\\
Noncommutative Tensor Rank Dichotomies,\\
and the $M_k(\C)$-to-$\mathrm{II}_1$-Factor Melting Phase Transition}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We compare three ways of using coefficients in a common operator algebra. For concise three-tensors over finite fields, magic-unitary isotopy implies classical isotopy. Over the complex numbers a graph construction makes ordered unitary isotopy undecidable for matrices of unspecified size, for algebras with a faithful trace, and for biunitaries in some nonzero unital $C^*$-algebra. The unit tensor forces partial isometries with magic support projections. In order four the graph construction works in each algebra without biunitarity, yielding undecidability when the witness algebra may vary. For unrestricted ordered tensor decompositions over matrices of unspecified size or the hyperfinite type $\mathrm{II}_1$ factor, rank equals the larger of the first and third flattening ranks. We contrast this formula with two constrained ranks. Extending the construction of Schaefer and {\v S}tefankovi{\v c} to stably finite rings, we obtain a family of affine pencils with adjoints. For each fixed polynomial system with parameters, the same pencil tests rational feasibility over matrices of unspecified size and real feasibility over the hyperfinite factor. We characterize the finite matrix sizes admitting a solution and exhibit a fixed pencil separating the two models.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

Isomorphism and rank of $3$-tensors lie at the crossroads of algebraic complexity, quantum information theory, invariant theory, and operator algebras. Over a classical field $K$, deciding whether two $3$-tensors are isotopic under $\GL_{n_1}(K) \times \GL_{n_2}(K) \times \GL_{n_3}(K)$ defines the complexity class $\TI$~\cite{GQ23}, while deciding whether a $3$-tensor has rank at most $r$ is $\NP$-complete over finite fields~\cite{Has90}, and $\ER$-complete over $\R$~\cite{SS,Shitov16}.

The order of multiplication and the quantifier on the witness algebra are essential. In an isotopy we multiply three unitary changes of coordinates in a specified order, with all entries in one algebra. For a tensor decomposition we drop unitarity. In a matrix pencil we instead constrain how variables recur. The following distinctions guide the proofs.
\begin{itemize}
\item A reflection theorem compares two witness sets inside a given algebra. To deduce undecidability one must specify which algebras the decision procedure ranges over. In particular, for a prescribed matrix size one can express unitarity and tensor equality by real polynomial equations.
\item A fixed format fixes the pencil dimensions, the number of entries to substitute and the threshold. It need not bound the dimension of the matrices substituted for those entries.
\item In the transition theorem the polynomial system is fixed before compiling the pencil. The input to this pencil consists only of the parameters. Allowing the system to vary defines a different decision problem.
\end{itemize}

\subsection{Overview of Main Results}

The comparison results use the graph game theorems of \cite{AMR+19,BCE} and the undecidability results of \cite{Slo19,Slo20}. The arithmetic construction builds on \cite[Section~3]{SS}.

\begin{mainthm}[Finite-Field Collapse vs.\ Complex Unitary Undecidability of Tensor Isotopy]
\label{thm:mainA}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Finite-field magic-unitary collapse (Theorems~\ref{thm:Fq-existence} and~\ref{thm:Fq-coset}, Corollary~\ref{cor:Fq-families}).} Over every finite field $\F_q$ in the magic-unitary model (with no inter-mode commutation assumed), existence of a quantum isotopism between concise $3$-tensors collapses unconditionally to classical isotopy: $C^*_{\mathrm{isot}}(\beta \to \beta') \neq \{0\} \iff \Isot(\beta, \beta') \neq \emptyset$. Moreover, full $C^*$-algebraic collapse $C^*_{\mathrm{isot}}(\beta \to \beta') \cong C(\Isot(\beta, \beta'))$ holds whenever the fiber-stabilizer regular-orbit condition~\eqref{eq:regular-orbit} is satisfied—in particular for all unit tensors $\langle n \rangle_{\F_q}$ (refuting any embedding of $S_4^+$), all matrix multiplication tensors $\langle a,b,c \rangle_{\F_q}$, all finite-dimensional unital associative $\F_q$-algebras, and all scalar-rigid concise $3$-tensors.
  \item \textbf{Complex unitary non-collapse and undecidability (Theorems~\ref{thm:C-noncollapse}, \ref{thm:3tensor-reflection}, and~\ref{thm:qLU-dichotomy}, Corollary~\ref{cor:3tensor-undec}).} Over $\C$ in the unitary model, $S_n^+ \hookrightarrow \QAut_U(\langle n \rangle)$ for $n \ge 4$, and the concise $n \times n \times (n+2)$ integer $3$-tensor $\widetilde{T}(\Gamma)$ satisfies exact bidirectional reflection
  \[
    \widetilde{T}(\Gamma_1) \cong_{q\text{-}\mathrm{isot}}^{\calM} \widetilde{T}(\Gamma_2) \iff \Gamma_1 \cong_{\calM} \Gamma_2
  \]
  simultaneously in the finite-dimensional ($q$), tracial ($qc$), and arbitrary-$C^*$ biunitary models. The three existence problems are undecidable by Corollary~\ref{cor:3tensor-undec}. The same reflection holds for normalized states in the shared-bus model below.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[The Cuntz-Algebra $\calO_2$ Corner and Unconditional $4$-Tensor Undecidability]
\label{thm:mainB}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Unconditional $\langle n \rangle$-rigidity (Theorem~\ref{thm:uncond-rigidity}).} Over \emph{every} nonzero unital $C^*$-algebra $\calA$ (no trace, no biunitarity assumed—including $\calO_2$ and $B(\calH)$), every unitary quantum isotopy $(U^{(1)}, U^{(2)}, V) \in U_n(\calA)^3$ of $\langle n \rangle$ is automatically biunitary and consists of partial isometries generating four magic unitaries $P, Q, R, S \in M_n(\calA)$.
  \item \textbf{Sharp $\calO_2$ Gram separation vs.\ liftability (Theorems~\ref{thm:O2-counterexample}, \ref{thm:selfadj-sep}, and~\ref{thm:rank1-obstruction}).} There exists an explicit non-block-diagonal unitary $U \in U_2(\calO_2)$ satisfying the full slice Gram-matrix identity for $(d_1, d_2) = (1, 2)$. However, every self-adjoint unitary preserving a sufficiently separated Gram matrix is automatically block-diagonal over every $\calA$, and any unitary quantum isotopy of $T = (E_{11}, E_{22}+E_{33})$ satisfies $a a^* + \frac{1}{2} c c^* \le 1_{\calA}$ with equality forcing $b=c=0$, so $U \in U_2(\calO_2)$ cannot lift to $T$.
  \item \textbf{Unconditional $4$-tensor reflection and undecidability (Theorem~\ref{thm:4tensor-reflection}, Corollary~\ref{cor:4tensor-undec}).} Over \emph{every} nonzero unital $C^*$-algebra $\calA$ (including $\calO_2$ and $B(\calH)$), the $4$-tensor $\widehat{T}^{(4)}(\Gamma) \in \C^{n \times n \times (n+2) \times (n+2)}$ enforces block separation by magic support projections and exact reflection $\widehat{T}^{(4)}(\Gamma_1) \cong_{U(\calA)} \widehat{T}^{(4)}(\Gamma_2) \iff \Gamma_1 \cong_{\calA} \Gamma_2$. The decision problem asking for a witness in \emph{some} nonzero unital $C^*$-algebra is undecidable.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Fixed-Format Rational Feasibility and the $3$-Tensor Rank Trichotomy]
\label{thm:mainC}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Minrank.} Over matrices of unspecified finite size, varying-format star-free minrank is recursively enumerable and undecidable. For every fixed polynomial system, a fixed pencil tests rational solvability as the parameters vary (Theorems~\ref{thm:varying-RE} and~\ref{thm:fixed-Q-capture}).
  \item \textbf{Exact $3$-tensor rank trichotomy (Theorems~\ref{thm:model1-collapse} and~\ref{thm:model2-collapse}, Propositions~\ref{prop:bipartite} and~\ref{prop:anchored}).} Over $\bigcup_{k \ge 1} M_k(\C)$ and $\RvN$, intrinsic $3$-tensor rank splits into three regimes:
  \begin{itemize}[leftmargin=1.8em]
    \item \emph{Central-third-mode rank} collapses on Ja'Ja' slice tensors to classical $\rk_\C(T)$ ($\PSPACE$);
    \item \emph{Unconstrained ordered triple-product rank} collapses for every $T \in \C^{n_1 \times n_2 \times n_3}$ all the way to the flattening rank $\min_{k \ge 1} \rk_{M_k(\C)}^{\mathrm{ord}}(T \otimes I_k) = \rk_{\RvN}^{\mathrm{ord}}(T \otimes 1_{\RvN}) = \max(\rk_\C(T_{(1)}), \rk_\C(T_{(3)})) \in \PP$, attained for nonzero tensors at $k = \max(\rk_\C(T_{(1)}), \rk_\C(T_{(3)}))$ (with an explicit $2 \times 2 \times 2$, $k=2$ separation $2 < 3$ on $T = (I_2, E_{12})$);
    \item \emph{Slice-anchored rank} equals $n + \minrk_{\calA}(A_0; A_1, \dots, A_n)$, transferring the rational feasibility test to the anchored model.
  \end{itemize}
\end{enumerate}
\end{mainthm}

\begin{mainthm}[The $\bigcup_{k \ge 1} M_k(\C)$-to-$\mathrm{II}_1$-Factor Melting Phase Transition]
\label{thm:mainD}
On the \emph{exact same} fixed-format $*$-linear matrix pencil $L^*(\theta;\xi)$ compiled from the self-adjoint Trace-Idempotent Gadget $\calS_{\mathrm{nc}}^*(\theta)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Over $\bigcup_{k \ge 1} M_k(\C)$, $\exists k \ge 1,\exists \xi \in M_k(\C)^n,\; \rk_{M_k(\C)} L^*(\theta;\xi) \le 2m$ holds if and only if $P(\theta, q) = 0$ is solvable over $\Q^s$ for rational parameters (Theorem~\ref{thm:melting}(1)).
  \item Over the hyperfinite $\mathrm{II}_1$ factor $\RvN$, $\exists \xi \in \RvN^n,\; \rk_{\RvN} L^*(\theta;\xi) \le 2m$ holds if and only if $P(\theta, x) = 0$ is solvable over $\R^s$ for real parameters (Theorem~\ref{thm:melting}(2)). For rational inputs this is decidable by real quantifier elimination.
  \item Varying-format pencils can encode exact projection relations of synchronous games (Theorem~\ref{thm:varying-RvN}).
\end{enumerate}
\end{mainthm}

\subsection{Notation and Preliminaries}

Throughout, $[n] := \{1, \dots, n\}$, $M_{p \times q}(\calA)$ denotes $p \times q$ matrices over a unital ring or $C^*$-algebra $\calA$, $M_n(\calA) := M_{n \times n}(\calA)$, and $E_{ij}$ denotes standard matrix units. For a nonzero unital $C^*$-algebra $\calA$, a matrix $U = (u_{ij}) \in M_n(\calA)$ is:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{unitary} ($U \in U_n(\calA)$) if $U^* U = U U^* = I_n \otimes 1_{\calA}$, i.e., $\sum_{k=1}^n u_{ki}^* u_{kj} = \delta_{ij} 1_{\calA}$ and $\sum_{k=1}^n u_{ik} u_{jk}^* = \delta_{ij} 1_{\calA}$;
  \item \emph{biunitary} ($U \in U_n^{\mathrm{bi}}(\calA)$, as in Wang's free unitary quantum group $U_n^+$~\cite{Wang98}) if both $U$ and its entrywise adjoint $\overline{U} := (u_{ij}^*)$ are unitary (equivalently, $U$ and $U^\T$ are unitary);
  \item a \emph{magic unitary} if each entry $p_{ij} \in \calA$ is an orthogonal projection ($p_{ij}^2 = p_{ij}^* = p_{ij}$) and $\sum_{j=1}^n p_{ij} = \sum_{i=1}^n p_{ij} = 1_{\calA}$ for all $i, j \in [n]$. Every magic unitary is automatically biunitary and orthogonal ($P^\T = P^* = P^{-1}$).
\end{itemize}
An element $u \in \calA$ is a \emph{partial isometry} if $u u^* u = u$, which in any $C^*$-algebra holds if and only if $u^* u$ is a projection (equivalently, $u u^*$ is a projection), since $(u u^* u - u)^*(u u^* u - u) = (u^* u)^3 - 2(u^* u)^2 + u^* u$.

For finite simple graphs $\Gamma_1, \Gamma_2$ on $n$ vertices with adjacency matrices $A_{\Gamma_1}, A_{\Gamma_2} \in \{0,1\}^{n \times n}$, we write $\Gamma_1 \cong_{\calA} \Gamma_2$ if there exists a magic unitary $P \in M_n(\calA)$ with $P A_{\Gamma_1} = A_{\Gamma_2} P$. Following~\cite{AMR+19,LMR20}, we write:
\begin{itemize}[leftmargin=1.8em]
  \item $\Gamma_1 \cong_q \Gamma_2$ if $\Gamma_1 \cong_{M_d(\C)} \Gamma_2$ for some $d \ge 1$;
  \item $\Gamma_1 \cong_{qc} \Gamma_2$ if $\Gamma_1 \cong_{\calA} \Gamma_2$ for some nonzero unital $C^*$-algebra $\calA$ admitting a faithful tracial state $\tau : \calA \to \C$;
  \item $\Gamma_1 \cong_{C^*} \Gamma_2$ if $\Gamma_1 \cong_{\calA} \Gamma_2$ for some nonzero unital $C^*$-algebra $\calA$.
\end{itemize}

\section{Quantum-to-Classical Dichotomy for \texorpdfstring{$3$}{3}-Tensor Isotopy: \texorpdfstring{$\F_q$ vs.\ $\C$}{Fq vs. C}}
\label{sec:dichotomy}

There are two natural $C^*$-algebraic models of quantum $3$-tensor isotopy: a \emph{discrete magic-unitary} (nonlocal-game) model over a finite field $\F_q$ (Model~A), and a \emph{continuous unitary} (compact quantum group) model over $\C$ (Model~B). We show that they exhibit diametrically opposite behavior.

\subsection{Three-Projection Commutativity and Abelian Group Collapse}

\begin{lemma}[Three-Projection Commutativity]
\label{lem:three-proj}
Let $P, Q, R$ be orthogonal projections in a $C^*$-algebra $\calA$ satisfying $PQ = PR = QR$. Then $P, Q, R$ pairwise commute.
\end{lemma}

\begin{proof}
Set $X := PQ = PR = QR$. Then $X^* = (QR)^* = RQ$, and
\[
  X X^* = (PR)(RQ) = P R^2 Q = (PR) Q = (PQ) Q = P Q^2 = PQ = X.
\]
Since $X X^*$ is self-adjoint, $X = X^*$. Hence $PQ = X = X^* = QP$, $PR = X = X^* = RP$, and $QR = X = X^* = RQ$.
\end{proof}

\begin{corollary}[Finite Abelian Group Collapse]
\label{cor:abelian-collapse}
Let $V, V'$ be finite abelian groups of the same order, and let $P = (p_{v,w})_{v \in V,\, w \in V'}$ be a magic unitary in a unital $C^*$-algebra $\calA$ preserving addition: $p_{v_1, w_1} p_{v_2, w_2} p_{v_1+v_2, w_3} = 0$ whenever $w_1 + w_2 \neq w_3$. Then all entries of $P$ pairwise commute, so $C^*(P)$ is commutative.
\end{corollary}

\begin{proof}
Fix any $v_1, v_2 \in V$ and $w_1, w_2 \in V'$, and set $P_1 := p_{v_1, w_1}$, $P_2 := p_{v_2, w_2}$, $P_3 := p_{v_1+v_2, w_1+w_2}$. Summing the relation $p_{v_1, w_1'} p_{v_2, w_2'} p_{v_1+v_2, w_3'} = 0$ ($w_1'+w_2' \neq w_3'$) over $w_3' \in V'$ (with $w_1'=w_1, w_2'=w_2$) gives $P_1 P_2 = P_1 P_2 P_3$; summing over $w_2' \in V'$ (with $w_1'=w_1, w_3'=w_1+w_2$) gives $P_1 P_3 = P_1 P_2 P_3$; and summing over $w_1' \in V'$ (with $w_2'=w_2, w_3'=w_1+w_2$) gives $P_2 P_3 = P_1 P_2 P_3$. By Lemma~\ref{lem:three-proj}, $P_1$ and $P_2$ commute.
\end{proof}

\subsection{Model~A: Magic-Unitary Quantum Isotopy over \texorpdfstring{$\F_q$}{Fq}}

View two $3$-tensors $T \in V_1 \otimes V_2 \otimes V_3$ and $T' \in V'_1 \otimes V'_2 \otimes V'_3$ over a finite field $\F_q$ as bilinear maps $\beta : V_1 \times V_2 \to V_3$ and $\beta' : V'_1 \times V'_2 \to V'_3$. Recall that $\beta$ is \emph{concise} if: (i) $\beta(x, V_2) = 0 \implies x = 0$; (ii) $\beta(V_1, y) = 0 \implies y = 0$; and (iii) $\Span_{\F_q}\{\beta(x,y)\} = V_3$.

A \emph{magic-unitary quantum isotopism} from $\beta$ to $\beta'$ in a unital $C^*$-algebra $\calA$ consists of three magic unitaries $P^{(\ell)} = (p^{(\ell)}_{v,w})_{v \in V_\ell,\, w \in V'_\ell}$ ($\ell = 1,2,3$) in $\calA$—with \emph{no commutation assumed between $P^{(1)}, P^{(2)}, P^{(3)}$}—such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item each $P^{(\ell)}$ is a quantum $\F_q$-linear isomorphism $V_\ell \to V'_\ell$ (preserving addition and scalar multiplication $p^{(\ell)}_{\lambda v, \lambda w} = p^{(\ell)}_{v, w}$ for $\lambda \in \F_q^\times$);
  \item for all $x \in V_1$, $y \in V_2$, $x' \in V'_1$, $y' \in V'_2$, $z' \in V'_3$,
  \begin{equation}
  \label{eq:Fq-isot}
    p^{(1)}_{x, x'}\, p^{(2)}_{y, y'}\, p^{(3)}_{\beta(x,y), z'} = 0 \qquad \text{whenever } \beta'(x', y') \neq z'.
  \end{equation}
\end{enumerate}
Let $C^*_{\mathrm{isot}}(\beta \to \beta')$ be the universal unital $C^*$-algebra generated by these relations, and let $\Isot(\beta, \beta') \subseteq \Iso_{\F_q}(V_1, V'_1) \times \Iso_{\F_q}(V_2, V'_2) \times \Iso_{\F_q}(V_3, V'_3)$ be the set of classical isotopisms.

\begin{theorem}[Unconditional Existence Collapse over $\F_q$]
\label{thm:Fq-existence}
For every pair of concise $3$-tensors $\beta, \beta'$ over any finite field $\F_q$,
\[
  C^*_{\mathrm{isot}}(\beta \to \beta') \neq \{0\} \iff \Isot(\beta, \beta') \neq \emptyset.
\]
Hence $\QTI_{\mathrm{isot}} = \TI$ unconditionally for all concise $3$-tensors over every finite field.
\end{theorem}

\begin{proof}
The backward direction is immediate by taking $\calA = \C$. Conversely, suppose $(P^{(1)}, P^{(2)}, P^{(3)})$ realizes a quantum isotopism in a nonzero unital $C^*$-algebra $\calA$ (forcing $|V_\ell| = |V'_\ell|$). By Corollary~\ref{cor:abelian-collapse}, each single-mode subalgebra $\calA_\ell := C^*(P^{(\ell)}) \subseteq \calA$ is commutative, and hence decomposes via a finite partition of unity of mutually orthogonal projections $\{E^{(\ell)}_{g_\ell}\}_{g_\ell \in \Iso_{\F_q}(V_\ell, V'_\ell)}$ satisfying
\[
  p^{(\ell)}_{v, w} = \sum_{\substack{g_\ell \in \Iso_{\F_q}(V_\ell, V'_\ell) \\ g_\ell(v) = w}} E^{(\ell)}_{g_\ell}.
\]
Fix $(g_1, g_3) \in \Iso_{\F_q}(V_1, V'_1) \times \Iso_{\F_q}(V_3, V'_3)$ and $y \in V_2$, $y' \in V'_2$. If there exists $x \in V_1$ with $\beta'(g_1(x), y') \neq g_3(\beta(x,y))$, then multiplying~\eqref{eq:Fq-isot} (with $x' = g_1(x)$ and $z' = g_3(\beta(x,y))$) on the left by $E^{(1)}_{g_1}$ and on the right by $E^{(3)}_{g_3}$—using $E^{(1)}_{g_1} p^{(1)}_{x, g_1(x)} = E^{(1)}_{g_1}$ and $p^{(3)}_{\beta(x,y), g_3(\beta(x,y))} E^{(3)}_{g_3} = E^{(3)}_{g_3}$—yields
\begin{equation}
\label{eq:E1-p2-E3}
  E^{(1)}_{g_1}\, p^{(2)}_{y, y'}\, E^{(3)}_{g_3} = 0.
\end{equation}
Setting $S(g_1, g_3; y) := \{y' \in V'_2 : \forall x \in V_1,\; \beta'(g_1(x), y') = g_3(\beta(x,y))\}$ and summing over $y' \in V'_2$ gives
\[
  E^{(1)}_{g_1} E^{(3)}_{g_3} = \sum_{y' \in S(g_1, g_3; y)} E^{(1)}_{g_1}\, p^{(2)}_{y, y'}\, E^{(3)}_{g_3}.
\]
Suppose $E^{(1)}_{g_1} E^{(3)}_{g_3} \neq 0$. Then $S(g_1, g_3; y) \neq \emptyset$ for every $y \in V_2$. Moreover, if $y'_1, y'_2 \in S(g_1, g_3; y)$, then $\beta'(g_1(x), y'_1 - y'_2) = 0$ for all $x \in V_1$; since $g_1$ is surjective and $\beta'$ is concise on $V'_2$, $y'_1 = y'_2$. Thus $S(g_1, g_3; y) = \{\phi(y)\}$ is a singleton for every $y \in V_2$. By linearity of $\beta, \beta', g_1, g_3$, $\phi : V_2 \to V'_2$ is $\F_q$-linear and satisfies $\beta'(g_1(x), \phi(y)) = g_3(\beta(x,y))$. If $\phi(y) = 0$, then $g_3(\beta(x,y)) = 0$ for all $x$, forcing $y = 0$ by conciseness of $\beta$ on $V_2$. Since $|V_2| = |V'_2|$, $\phi \in \Iso_{\F_q}(V_2, V'_2)$, so $(g_1, \phi, g_3) \in \Isot(\beta, \beta')$. Finally, $\sum_{g_1, g_3} E^{(1)}_{g_1} E^{(3)}_{g_3} = 1_{\calA} \neq 0$, so at least one product $E^{(1)}_{g_1} E^{(3)}_{g_3}$ is nonzero, proving $\Isot(\beta, \beta') \neq \emptyset$.
\end{proof}

We now go beyond existence collapse to full $C^*$-algebraic collapse $C^*_{\mathrm{isot}}(\beta \to \beta') \cong C(\Isot(\beta, \beta'))$. When $\Isot(\beta, \beta') \neq \emptyset$, choosing a classical basepoint $(\gamma_1, \gamma_2, \gamma_3) \in \Isot(\beta, \beta')$ gives a canonical isomorphism $C^*_{\mathrm{isot}}(\beta \to \beta') \cong C^*_{\mathrm{isot}}(\beta \to \beta)$, so without loss of generality we set $\beta' = \beta$. Let $I_{13} := \{(g_1, g_3) : \exists g_2,\; (g_1, g_2, g_3) \in \Aut_{\mathrm{isot}}(\beta)\}$; by conciseness, each $(g_1, g_3) \in I_{13}$ determines a unique $g_2 =: \phi(g_1, g_3) \in \GL(V_2)$, and $E^{(1)}_{g_1} E^{(3)}_{g_3} = 0$ for $(g_1, g_3) \notin I_{13}$.

Define the two \emph{fiber subgroups} of $\Aut_{\mathrm{isot}}(\beta)$ and, for each $y \in V_2$, their \emph{point stabilizers}:
\begin{align*}
  H_1 &:= \{g_1 \in \GL(V_1) : \exists g_2,\; (g_1, g_2, I_{V_3}) \in \Aut_{\mathrm{isot}}(\beta)\}, \\
  K_1(y) &:= \{g_1 \in H_1 : \phi(g_1, I_{V_3})(y) = y\}, \\
  H_3 &:= \{g_3 \in \GL(V_3) : \exists g_2,\; (I_{V_1}, g_2, g_3) \in \Aut_{\mathrm{isot}}(\beta)\}, \\
  K_3(y) &:= \{g_3 \in H_3 : \phi(I_{V_1}, g_3)(y) = y\}.
\end{align*}
For each $y \in V_2$ and each coset $g_1 K_1(y)$ (resp.\ $g_3 K_3(y)$), define the coarse-grained projections
\[
  F^{(1)}_{g_1 K_1(y)} := \sum_{h_1 \in g_1 K_1(y)} E^{(1)}_{h_1}, \qquad F^{(3)}_{g_3 K_3(y)} := \sum_{h_3 \in g_3 K_3(y)} E^{(3)}_{h_3}.
\]

\begin{theorem}[Stabilizer-Coset Commutativity and Regular-Orbit Full $C^*$-Collapse]
\label{thm:Fq-coset}
Let $\beta : V_1 \times V_2 \to V_3$ and $\beta' : V'_1 \times V'_2 \to V'_3$ be concise $3$-tensors over any finite field $\F_q$ (with $\beta' = \beta$ after basepoint reduction).
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Universal coset commutativity.} For every $y \in V_2$ and every $(g_1, g_2, g_3) \in \Aut_{\mathrm{isot}}(\beta)$ with $y' := g_2(y)$, the three projections $F^{(1)}_{g_1 K_1(y)}$, $p^{(2)}_{y, y'}$, and $F^{(3)}_{g_3 K_3(y)}$ satisfy
  \[
    F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'} = p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)} = F^{(1)}_{g_1 K_1(y)}\, F^{(3)}_{g_3 K_3(y)},
  \]
  and hence pairwise commute.
  \item \textbf{Regular-orbit full $C^*$-collapse.} If either
  \begin{equation}
  \label{eq:regular-orbit}
    \bigcap_{\substack{y \in V_2 \\ K_1(y) = \{I\}}} K_3(y) = \{I\} \qquad \text{or} \qquad \bigcap_{\substack{y \in V_2 \\ K_3(y) = \{I\}}} K_1(y) = \{I\}
  \end{equation}
  (in particular, if some single $y_0 \in V_2$ has $K_1(y_0) = K_3(y_0) = \{I\}$), then full $C^*$-algebraic collapse holds:
  \[
    C^*_{\mathrm{isot}}(\beta \to \beta') \cong C(\Isot(\beta, \beta')).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) From~\eqref{eq:E1-p2-E3}, for all $(h_1, h_3) \in \GL(V_1) \times \GL(V_3)$ and $w' \in V_2$,
\begin{equation}
\label{eq:vanish-triple}
  E^{(1)}_{h_1}\, p^{(2)}_{y, w'}\, E^{(3)}_{h_3} = 0 \qquad \text{whenever } (h_1, h_3) \notin I_{13} \text{ or } \phi(h_1, h_3)(y) \neq w'.
\end{equation}
Fix $(g_1, g_2, g_3) \in \Aut_{\mathrm{isot}}(\beta)$ and $y' := g_2(y)$. We verify three exact membership claims:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Claim A:} If $h_1 \in g_1 K_1(y)$ and $(h_1, h_3) \in I_{13}$ satisfies $\phi(h_1, h_3)(y) = y'$, then $h_3 \in g_3 K_3(y)$. Indeed, write $h_1 = g_1 a_1$ with $(a_1, k_2, I) \in \Aut_{\mathrm{isot}}(\beta)$ and $k_2(y) = y$. Multiplying $(g_1, g_2, g_3)^{-1}(h_1, \phi(h_1, h_3), h_3)$ on the left by $(a_1, k_2, I)^{-1}$ gives $(I, k_2^{-1} g_2^{-1} \phi(h_1, h_3), g_3^{-1} h_3) \in \Aut_{\mathrm{isot}}(\beta)$, whose middle component fixes $y$; hence $g_3^{-1} h_3 \in K_3(y)$.
  \item \emph{Claim B:} Symmetrically, if $h_3 \in g_3 K_3(y)$ and $(h_1, h_3) \in I_{13}$ satisfies $\phi(h_1, h_3)(y) = y'$, then $h_1 \in g_1 K_1(y)$ (write $h_3 = g_3 a_3$ with $(I, k'_2, a_3) \in \Aut_{\mathrm{isot}}(\beta)$, $k'_2(y)=y$, and multiply on the right by $(I, k'_2, a_3)^{-1}$).
  \item \emph{Claim C:} For all $h_1 = g_1 a_1 \in g_1 K_1(y)$ and $h_3 = g_3 a_3 \in g_3 K_3(y)$, \[(g_1, g_2, g_3)(a_1, k_2, I)(I, k'_2, a_3) = (h_1, g_2 k_2 k'_2, h_3) \in \Aut_{\mathrm{isot}}(\beta)\] maps $y \mapsto g_2(k_2(k'_2(y))) = y'$.
\end{itemize}
Summing~\eqref{eq:vanish-triple} using Claims A, B, C gives:
\begin{align*}
  F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'}\, \bigl(1 - F^{(3)}_{g_3 K_3(y)}\bigr) &= 0 \implies F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'} = F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)}, \\
  \bigl(1 - F^{(1)}_{g_1 K_1(y)}\bigr)\, p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)} &= 0 \implies p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)} = F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)}, \\
  F^{(1)}_{g_1 K_1(y)}\, \bigl(1 - p^{(2)}_{y, y'}\bigr)\, F^{(3)}_{g_3 K_3(y)} &= 0 \implies F^{(1)}_{g_1 K_1(y)}\, F^{(3)}_{g_3 K_3(y)} = F^{(1)}_{g_1 K_1(y)}\, p^{(2)}_{y, y'}\, F^{(3)}_{g_3 K_3(y)}.
\end{align*}
By Lemma~\ref{lem:three-proj}, $F^{(1)}_{g_1 K_1(y)}$, $p^{(2)}_{y, y'}$, and $F^{(3)}_{g_3 K_3(y)}$ pairwise commute.

(2) Assume the first condition in~\eqref{eq:regular-orbit} (the second is symmetric), and set $S := \{y \in V_2 : K_1(y) = \{I\}\}$. Fix any $g_1 \in \GL(V_1)$, $g_3 \in \GL(V_3)$, and $y \in S$. If there exists $h_3 \in g_3 K_3(y)$ with $(g_1, h_3) \in I_{13}$, then $g_3 K_3(y) = h_3 K_3(y)$, so part~(1) applied to $(g_1, \phi(g_1, h_3), h_3)$ shows that $E^{(1)}_{g_1} = F^{(1)}_{g_1 K_1(y)}$ commutes with $F^{(3)}_{g_3 K_3(y)} = F^{(3)}_{h_3 K_3(y)}$. Otherwise, no $h_3 \in g_3 K_3(y)$ satisfies $(g_1, h_3) \in I_{13}$, so $E^{(1)}_{g_1} F^{(3)}_{g_3 K_3(y)} = 0$, which trivially commutes as well. Thus $E^{(1)}_{g_1}$ commutes with $F^{(3)}_{g_3 K_3(y)}$ for all $y \in S$.

Since $\bigcap_{y \in S} K_3(y) = \{I\}$, we have $\bigcap_{y \in S} g_3 K_3(y) = \{g_3\}$, so inside the commutative $C^*$-algebra $C^*(P^{(3)})$,
\[
  E^{(3)}_{g_3} = \prod_{y \in S} F^{(3)}_{g_3 K_3(y)}.
\]
Hence $E^{(1)}_{g_1}$ commutes with $E^{(3)}_{g_3}$ for all $g_1, g_3$. For each $(g_1, g_2, g_3) \in \Aut_{\mathrm{isot}}(\beta)$, $F := E^{(1)}_{g_1} E^{(3)}_{g_3}$ is an orthogonal projection. For every $y \in V_2$, $E^{(1)}_{g_1}(1 - p^{(2)}_{y, g_2(y)}) E^{(3)}_{g_3} = 0$ gives
\[
  F\bigl(1 - p^{(2)}_{y, g_2(y)}\bigr) F = E^{(3)}_{g_3}\bigl(E^{(1)}_{g_1}(1 - p^{(2)}_{y, g_2(y)}) E^{(3)}_{g_3}\bigr) E^{(1)}_{g_1} = 0,
\]
whence $(1 - p^{(2)}_{y, g_2(y)}) F = 0$, i.e., $p^{(2)}_{y, g_2(y)} F = F$. Taking the product over all $y \in V_2$ in $C^*(P^{(2)})$ gives $E^{(2)}_{g_2} F = F$. Summing over $(g_1, g_3)$ expresses every $E^{(2)}_{g_2}$ as $\sum_{(g_1, g_2, g_3) \in \Aut} E^{(1)}_{g_1} E^{(3)}_{g_3}$, so $C^*_{\mathrm{isot}}(\beta \to \beta)$ is commutative and isomorphic to $C(\Aut_{\mathrm{isot}}(\beta))$.
\end{proof}

\begin{corollary}[Full $C^*$-Collapse for Canonical Non-Rigid $\F_q$ Families]
\label{cor:Fq-families}
Over every finite field $\F_q$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Unit tensors $\langle n \rangle_{\F_q}$ (no $S_4^+$ embedding).} For every $n \ge 1$, $C^*_{\mathrm{isot}}(\langle n \rangle_{\F_q} \to \langle n \rangle_{\F_q}) \cong C(S_n \ltimes ((\F_q^\times)^n \times (\F_q^\times)^n))$. In particular, unlike Model~B over $\C$, Wang's noncommutative $S_n^+$ ($n \ge 4$) does not embed into $C^*_{\mathrm{isot}}(\langle n \rangle_{\F_q})$.
  \item \textbf{Matrix multiplication tensors $\langle a,b,c \rangle_{\F_q}$.} For all $a,b,c \ge 1$, full $C^*$-collapse holds for $\langle a,b,c \rangle_{\F_q} : M_{a \times b}(\F_q) \times M_{b \times c}(\F_q) \to M_{a \times c}(\F_q)$.
  \item \textbf{Unital associative $\F_q$-algebras.} For every finite-dimensional unital associative $\F_q$-algebra $A$ with multiplication $\mu_A : A \times A \to A$, full $C^*$-collapse holds.
  \item \textbf{Scalar-rigid concise $3$-tensors.} Every concise $3$-tensor with $\Aut_{\mathrm{isot}}(\beta) = \{(\lambda_1 I, \lambda_2 I, \lambda_1\lambda_2 I)\}$ satisfies full $C^*$-collapse.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Every isotopism of $\langle n \rangle_{\F_q}$ has the form $(P_\sigma D_1, P_\sigma D_2, P_\sigma D_1 D_2)$ ($\sigma \in S_n$, $D_1, D_2 \in (\F_q^\times)^n$), so $H_1 = \{D_1\}$ acts on $V_2 = \F_q^n$ by $D_1^{-1}$ and $H_3 = \{D_3\}$ acts by $D_3$. For $y_0 = (1,\dots,1)$, $K_1(y_0) = K_3(y_0) = \{I\}$, so Theorem~\ref{thm:Fq-coset}(2) applies.

(2) Any $(g_1, g_2, I) \in \Aut_{\mathrm{isot}}(\langle a,b,c \rangle_{\F_q})$ satisfies $g_1(X) g_2(Y) = XY$; testing $X = E_{ij}$ yields $g_2(Y) = BY$ for a unique $B \in \GL_b(\F_q)$ (and $g_1(X) = X B^{-1}$). Symmetrically, $(I, g_2, g_3)$ has $g_2(Y) = Y C$ for $C \in \GL_c(\F_q)$. If $b \le c$, every rank-$b$ matrix $Y \in M_{b \times c}(\F_q)$ has $K_1(Y) = \{I_b\}$, and $\bigcap_{\rk(Y)=b} K_3(Y) = \{C \in \GL_c(\F_q) : YC = Y\;\forall\,\rk(Y)=b\} = \{I_c\}$; if $b \ge c$, the roles of $K_1, K_3$ reverse. Theorem~\ref{thm:Fq-coset}(2) applies in both cases.

(3) Setting $x = 1_A$ in $g_1(x) g_2(y) = xy$ gives $g_2(y) = u^{-1} y$ with $u = g_1(1_A) \in A^\times$; symmetrically $(I_A, g_2, g_3)$ gives $g_2(y) = y v$ with $v \in A^\times$. At $y_0 = 1_A$, $K_1(1_A) = K_3(1_A) = \{I\}$.

(4) Here $H_1 = H_3 = \F_q^\times I$, so $K_1(y_0) = K_3(y_0) = \{I\}$ for any nonzero $y_0 \in V_2$.
\end{proof}

\begin{remark}[Abstract Projection Obstruction for Doubly Non-Regular Fibers]
\label{rem:4x4-obstruction}
In Theorem~\ref{thm:Fq-coset}, the remaining open case is when both intersections in~\eqref{eq:regular-orbit} are nontrivial. One cannot deduce $E^{(1)}_{g_1}(1 - E^{(2)}_{g_2}) E^{(3)}_{g_3} = 0$ from $E^{(1)}_{g_1}(1 - p^{(2)}_{y, g_2(y)}) E^{(3)}_{g_3} = 0$ ($\forall y$) by abstract projection algebra alone: in $M_4(\C)$, taking $P_1 = \diag(1,1,0,0)$, $P_2 = \diag(1,0,1,0)$, $u = \frac{1}{2}(1,1,1,1)^\T$, $v = \frac{1}{2}(1,1,1,-1)^\T$, $A = u u^\T$, and $B = v v^\T$ yields $A(1 - P_1)B = A(1 - P_2)B = 0$ yet $u^\T(1 - P_1 P_2)v = \frac{1}{4} \neq 0$, so $A(1 - P_1 P_2)B \neq 0$.
\end{remark}

\subsection{Model~B: Failure of Collapse for Complex Unitary Quantum Isotopy}

In Model~B, two complex $3$-tensors $T, T' \in \C^{n_1} \otimes \C^{n_2} \otimes \C^{n_3}$ admit a \emph{unitary quantum isotopy} over a nonzero unital $C^*$-algebra $\calA$ if there exist $(U^{(1)}, U^{(2)}, U^{(3)}) \in U_{n_1}(\calA) \times U_{n_2}(\calA) \times U_{n_3}(\calA)$—with no commutation assumed among their entries—satisfying
\begin{equation}
\label{eq:C-isot}
  \sum_{a=1}^{n_1} \sum_{b=1}^{n_2} \sum_{c=1}^{n_3} T_{abc}\, u^{(1)}_{ia}\, u^{(2)}_{jb}\, u^{(3)}_{kc} = T'_{ijk}\, 1_{\calA} \qquad \forall\, i \in [n_1],\; j \in [n_2],\; k \in [n_3].
\end{equation}
When $T' = T$, the universal $C^*$-algebra of such triples defines the unitary quantum automorphism group $\QAut_U(T)$. In stark contrast to Model~A over $\F_q$, quantum-to-classical collapse fails in Model~B for both symmetries and existence.

\begin{theorem}[Failure of Quantum-to-Classical Collapse over $\C$]
\label{thm:C-noncollapse}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Symmetry non-collapse.} For every $n \ge 4$, $\QAut_U(\langle n \rangle)$ contains Wang's noncommutative quantum permutation group $S_n^+$~\cite{Wang98}.
  \item \textbf{Existence non-collapse ($24 \times 24 \times 25$ counterexample, modulo~\cite{AMR+19}).} For any finite simple graph $\Gamma$ on $n$ vertices with adjacency matrix $A_\Gamma \in \{0,1\}^{n \times n}$, define the concise $n \times n \times (n+1)$ tensor
  \[
    T(\Gamma) := \sum_{i=1}^n e_i \otimes e_i \otimes e_i + \sum_{i,j=1}^n (A_\Gamma)_{ij}\, e_i \otimes e_j \otimes e_{n+1}.
  \]
  If $\Gamma_1 \cong_q \Gamma_2$, then $T(\Gamma_1)$ and $T(\Gamma_2)$ are unitarily quantum isotopic in the same $C^*$-algebra. Conversely, if neither $\Gamma_1$ nor $\Gamma_2$ is of the form $K_r \sqcup \overline{K}_{n-r}$, then $T(\Gamma_1) \cong_{\GL} T(\Gamma_2) \iff \Gamma_1 \cong \Gamma_2$. Applying this to the $24$-vertex pair of~\cite{AMR+19} yields an explicit pair of concise $24 \times 24 \times 25$ complex $3$-tensors that are unitarily quantum isotopic yet not classically $\GL$-isotopic.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $P = (p_{ij}) \in M_n(C(S_n^+))$ be the fundamental magic unitary of $S_n^+$. Setting $U^{(1)} = U^{(2)} = U^{(3)} = P$ gives $\sum_{a=1}^n p_{ia} p_{ja} p_{ka} = \delta_{ij}\delta_{jk} \sum_{a=1}^n p_{ia} = \delta_{ijk} 1_{C(S_n^+)}$. Since $C(S_n^+)$ is noncommutative for $n \ge 4$~\cite{Wang98}, $C(\QAut_U(\langle n \rangle))$ is noncommutative.

(2) If $P \in M_n(\calA)$ is a magic unitary with $P A_{\Gamma_1} = A_{\Gamma_2} P$, then $P A_{\Gamma_1} P^\T = A_{\Gamma_2}$, so $U^{(1)} = U^{(2)} = P$ and $U^{(3)} = P \oplus 1_{\calA}$ satisfy~\eqref{eq:C-isot} from $T(\Gamma_1)$ to $T(\Gamma_2)$.

For classical reflection, suppose $(X \otimes Y \otimes Z) T(\Gamma_1) = T(\Gamma_2)$ with $X, Y \in \GL_n(\C)$ and $Z \in \GL_{n+1}(\C)$. Then $M \mapsto X M Y^\T$ maps $\calM_1 := \Span_\C\{E_{11}, \dots, E_{nn}, A_{\Gamma_1}\}$ onto $\calM_2 := \Span_\C\{E_{11}, \dots, E_{nn}, A_{\Gamma_2}\}$, preserving matrix rank. We claim the only rank-$1$ matrices in $\calM_\alpha$ are nonzero scalar multiples of $E_{11}, \dots, E_{nn}$. Indeed, if $D + c A_{\Gamma_\alpha} = u v^\T$ ($D$ diagonal, $c \neq 0$), then $(A_{\Gamma_\alpha})_{ij} = c^{-1} u_i v_j$ for $i \neq j$. Symmetry of $A_{\Gamma_\alpha}$ forces $S := \{i : u_i \neq 0\} = \{j : v_j \neq 0\}$, and $(A_{\Gamma_\alpha})_{ij} \neq 0$ for all distinct $i, j \in S$, making $\Gamma_\alpha = K_{|S|} \sqcup \overline{K}_{n-|S|}$, excluded by hypothesis. Thus $M \mapsto X M Y^\T$ permutes $\{\C E_{11}, \dots, \C E_{nn}\}$, so $X = P_\sigma D_1$ and $Y = P_\sigma D_2$ for a common $\sigma \in S_n$ and invertible diagonal $D_1, D_2$. Comparing off-diagonal supports in $P_\sigma(D_1 A_{\Gamma_1} D_2) P_\sigma^\T \in \calM_2$ forces $P_\sigma A_{\Gamma_1} P_\sigma^\T = A_{\Gamma_2}$, i.e., $\Gamma_1 \cong \Gamma_2$. The $24$-vertex $9$-regular graph pair of~\cite{AMR+19} is not of the form $K_r \sqcup \overline{K}_{24-r}$, yielding the $24 \times 24 \times 25$ counterexample.
\end{proof}

\section{Undecidability of Unitary \texorpdfstring{$3$}{3}-Tensor Quantum Isotopy and Tripartite Quantum-\texorpdfstring{$\LU$}{LU} Equivalence}
\label{sec:3tensor-undec}

We now upgrade the functor $T(\Gamma)$ to an $n \times n \times (n+2)$ tensor $\widetilde{T}(\Gamma)$ that reflects quantum graph isomorphism \emph{bidirectionally}, establishing undecidability of unitary $3$-tensor quantum isotopy and entanglement-assisted tripartite quantum-$\LU$ equivalence.

\subsection{Automatic Biunitarity of \texorpdfstring{$\QAut_U(\langle n \rangle)$}{QAutU(<n>)}}

We first prove that the unit tensor $\langle n \rangle = \sum_{a=1}^n e_a \otimes e_a \otimes e_a$ is unconditionally rigid over \emph{every} nonzero unital $C^*$-algebra $\calA$, with no trace and no biunitarity assumed.

\begin{theorem}[Unconditional Rigidity and Automatic Biunitarity of $\QAut_U(\langle n \rangle)$]
\label{thm:uncond-rigidity}
Let $\calA$ be any nonzero unital $C^*$-algebra (no trace, no biunitarity assumed—in particular $\calA = \calO_2$ or $B(\calH)$), let $n \ge 1$, and let $(U^{(1)}, U^{(2)}, V) \in U_n(\calA)^3$ satisfy
\begin{equation}
\label{eq:unit-isot}
  \sum_{a=1}^n u^{(1)}_{ia}\, u^{(2)}_{ja}\, v_{ka} = \delta_{ijk}\, 1_{\calA} \qquad \forall\, i,j,k \in [n].
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Every entry $u^{(1)}_{ka}, u^{(2)}_{ka}, v_{ka}$ is a partial isometry in $\calA$.
  \item The four $n \times n$ matrices $P = (p_{ka})$, $Q = (q_{ka})$, $R = (r_{ka})$, and $S = (s_{ka})$ defined by
  \begin{align*}
    p_{ka} &:= u^{(1)}_{ka}(u^{(1)}_{ka})^* = v_{ka}^* v_{ka}, &
    q_{ka} &:= (u^{(1)}_{ka})^* u^{(1)}_{ka} = u^{(2)}_{ka}(u^{(2)}_{ka})^*, \\
    r_{ka} &:= (u^{(2)}_{ka})^* u^{(2)}_{ka}, &
    s_{ka} &:= v_{ka} v_{ka}^*
  \end{align*}
  are magic unitaries in $\calA$.
  \item All three matrices $U^{(1)}, U^{(2)}, V$ are automatically biunitary ($U^{(1)}, U^{(2)}, V \in U_n^{\mathrm{bi}}(\calA)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Algebraic identities).} Multiplying~\eqref{eq:unit-isot} on the left by $(u^{(1)}_{ia'})^*$ and summing over $i \in [n]$ using $U^{(1)*} U^{(1)} = I_n$ yields
\begin{equation}
\label{eq:alg1}
  u^{(2)}_{ja'}\, v_{ka'} = \delta_{jk}\, (u^{(1)}_{ja'})^*.
\end{equation}
Multiplying~\eqref{eq:alg1} on the left by $(u^{(2)}_{ja})^*$ and summing over $j \in [n]$ using $U^{(2)*} U^{(2)} = I_n$ gives $\delta_{aa'} v_{ka'} = (u^{(2)}_{ka})^* (u^{(1)}_{ka'})^*$; taking adjoints and swapping $a \leftrightarrow a'$ gives
\begin{equation}
\label{eq:alg2}
  u^{(1)}_{ka}\, u^{(2)}_{ka'} = \delta_{aa'}\, v_{ka}^*.
\end{equation}
From~\eqref{eq:alg1}--\eqref{eq:alg2} we immediately deduce:
\begin{itemize}[leftmargin=1.8em]
  \item for $a \neq a'$, multiplying $u^{(1)}_{ka} u^{(2)}_{ka'} = 0$ on the right by $v_{ka'}$ gives $u^{(1)}_{ka}(u^{(1)}_{ka'})^* = 0$;
  \item for $j \neq k$, multiplying $u^{(2)}_{ja} v_{ka} = 0$ on the left by $u^{(1)}_{ja}$ gives $v_{ja}^* v_{ka} = 0$;
  \item for all $k, a$, multiplying $u^{(2)}_{ka} v_{ka} = (u^{(1)}_{ka})^*$ on the left by $u^{(1)}_{ka}$ gives $u^{(1)}_{ka}(u^{(1)}_{ka})^* = v_{ka}^* v_{ka}$.
\end{itemize}

\emph{Step 2 ($Q$ is a magic unitary).} Set $q_{ka} := (u^{(1)}_{ka})^* u^{(1)}_{ka} \ge 0$. From $U^{(1)*} U^{(1)} = I_n$, $\sum_{k=1}^n q_{ka} = 1_{\calA}$ for all $a \in [n]$, whence $0 \le q_{ka} \le 1_{\calA}$. For fixed $k \in [n]$ and $a \neq a'$,
\[
  q_{ka} q_{ka'} = (u^{(1)}_{ka})^*\bigl(u^{(1)}_{ka}(u^{(1)}_{ka'})^*\bigr) u^{(1)}_{ka'} = 0.
\]
Hence $q_{k1}, \dots, q_{kn}$ are pairwise orthogonal self-adjoint elements generating a commutative $C^*$-subalgebra of $\calA$. On every character $\chi$ of this subalgebra, at most one $\chi(q_{ka})$ is nonzero and $\chi(q_{ka}) \in [0,1]$, so $\chi(\sum_{a=1}^n q_{ka}) \le 1$. By Gelfand duality, $1_{\calA} - \sum_{a=1}^n q_{ka} \ge 0$ for every $k \in [n]$. Summing these $n$ positive elements over $k \in [n]$ gives
\[
  \sum_{k=1}^n \left(1_{\calA} - \sum_{a=1}^n q_{ka}\right) = n \cdot 1_{\calA} - \sum_{a=1}^n \left(\sum_{k=1}^n q_{ka}\right) = n \cdot 1_{\calA} - n \cdot 1_{\calA} = 0.
\]
Every summand therefore vanishes: $\sum_{a=1}^n q_{ka} = 1_{\calA}$. Multiplying by $q_{ka}$ gives $q_{ka} = q_{ka}^2$, so $Q = (q_{ka})$ is a magic unitary in $\calA$.

\emph{Step 3 ($P, R, S$ are magic unitaries).} Since $q_{ka} = (u^{(1)}_{ka})^* u^{(1)}_{ka}$ is a projection, $u^{(1)}_{ka}$ is a partial isometry, so $p_{ka} = u^{(1)}_{ka}(u^{(1)}_{ka})^* = v_{ka}^* v_{ka}$ is a projection with row sums $\sum_a u^{(1)}_{ka}(u^{(1)}_{ka})^* = 1_{\calA}$ and column sums $\sum_k v_{ka}^* v_{ka} = 1_{\calA}$; thus $P$ is a magic unitary.

For $U^{(2)}$,~\eqref{eq:alg1} and $v_{ka} v_{ka}^* \le \sum_{a'} v_{ka'} v_{ka'}^* = 1_{\calA}$ give
\[
  q_{ka} = (u^{(1)}_{ka})^* u^{(1)}_{ka} = u^{(2)}_{ka}(v_{ka} v_{ka}^*)(u^{(2)}_{ka})^* \le u^{(2)}_{ka}(u^{(2)}_{ka})^*.
\]
Summing over $a \in [n]$ gives $\sum_{a=1}^n (u^{(2)}_{ka}(u^{(2)}_{ka})^* - q_{ka}) = 1_{\calA} - 1_{\calA} = 0$, so $u^{(2)}_{ka}(u^{(2)}_{ka})^* = q_{ka}$. Hence $u^{(2)}_{ka}$ is a partial isometry and $r_{ka} := (u^{(2)}_{ka})^* u^{(2)}_{ka}$ is a projection satisfying $r_{ka} r_{ka'} = (u^{(2)}_{ka})^* q_{ka} q_{ka'} u^{(2)}_{ka'} = 0$ ($a \neq a'$). Thus $1_{\calA} - \sum_{a=1}^n r_{ka} \ge 0$; summing over $k$ using $\sum_k r_{ka} = 1_{\calA}$ yields $\sum_a r_{ka} = 1_{\calA}$, so $R$ is a magic unitary.

For $V$, $v_{ka}^* v_{ka} = p_{ka}$ is a projection, so $v_{ka}$ is a partial isometry and $s_{ka} := v_{ka} v_{ka}^*$ is a projection with $s_{ja} s_{ka} = v_{ja}(v_{ja}^* v_{ka}) v_{ka}^* = 0$ ($j \neq k$). Hence $1_{\calA} - \sum_{k=1}^n s_{ka} \ge 0$; summing over $a$ using $\sum_a s_{ka} = 1_{\calA}$ yields $\sum_k s_{ka} = 1_{\calA}$, so $S$ is a magic unitary.

\emph{Step 4 (Automatic biunitarity).} We have $(\overline{U^{(1)}} \overline{U^{(1)}}^*)_{kk'} = \sum_{a=1}^n (u^{(1)}_{ka})^* u^{(1)}_{k'a}$, which equals $\sum_a q_{ka} = 1_{\calA}$ for $k = k'$ and vanishes for $k \neq k'$ because $(u^{(1)}_{ka})^* u^{(1)}_{k'a} = (u^{(1)}_{ka})^* p_{ka} p_{k'a} u^{(1)}_{k'a} = 0$. Similarly, $(\overline{U^{(1)}}^* \overline{U^{(1)}})_{aa'} = \sum_{k=1}^n u^{(1)}_{ka}(u^{(1)}_{ka'})^* = \delta_{aa'} 1_{\calA}$. Identical calculations using $(Q,R)$ for $U^{(2)}$ and $(S,P)$ for $V$ prove $U^{(1)}, U^{(2)}, V \in U_n^{\mathrm{bi}}(\calA)$.
\end{proof}

\begin{remark}
The magic unitaries of Theorem~\ref{thm:uncond-rigidity} are made from support projections. For any scalar phase $\lambda\ne1$, the triple $(\lambda I,\overline{\lambda}I,I)$ fixes the unit tensor. Its first matrix has entries which are not all projections, although all four support arrays are identity matrices. In particular the distinction persists over $\calO_2$.
\end{remark}
\subsection{Noncommutative Slice Gram-Matrix Invariance}

Write $T, T' \in \C^n \otimes \C^n \otimes \C^m$ via their mode-$3$ slices $M_c, M'_k \in M_n(\C)$ ($(M_c)_{ab} := T_{abc}$, $(M'_k)_{ij} := T'_{ijk}$).

\begin{lemma}[Slice Gram-Matrix Invariance and Block-Diagonalization]
\label{lem:gram-invariance}
Let the three unitary matrices $U^{(1)},U^{(2)},U^{(3)}$ of sizes $n,n,m$ give an isotopy from $T$ to $T^\prime$ over a nonzero unital $C^*$-algebra $\calA$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Exact Gram identity (no trace or biunitarity needed).} For all $k, l \in [m]$,
  \begin{equation}
  \label{eq:gram-id}
    \sum_{c, c'=1}^m \Tr(M_c^* M_{c'})\, (u^{(3)}_{kc})^* u^{(3)}_{lc'} = \Tr(M'^*_k M'_l)\, 1_{\calA}.
  \end{equation}
  \item \textbf{Block-diagonal separation.} Suppose $\Tr(M_c^* M_{c'}) = d_c \delta_{cc'}$ and $\Tr(M'^*_k M'_l) = d_k \delta_{kl}$ with
  \[
    0 < d_1 = \dots = d_n < d_{n+1} < \dots < d_m.
  \]
  If either (a) $\calA$ has a faithful tracial state $\tau$, or (b) $U^{(3)} \in U_m^{\mathrm{bi}}(\calA)$ is biunitary, then $U^{(3)}$ is block-diagonal: $U^{(3)} = V \oplus w_{n+1} \oplus \dots \oplus w_m$ with $V \in U_n(\calA)$ (resp.\ $U_n^{\mathrm{bi}}(\calA)$) and $w_{n+1}, \dots, w_m \in U(\calA)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Take the adjoint of~\eqref{eq:C-isot} for index $k$, multiply on the right by~\eqref{eq:C-isot} for index $l$, and sum over $i, j \in [n]$. Summing first over $i$ uses $\sum_i (u^{(1)}_{ia})^* u^{(1)}_{ia'} = \delta_{aa'} 1_{\calA}$, and summing next over $j$ uses $\sum_j (u^{(2)}_{jb})^* u^{(2)}_{jb'} = \delta_{bb'} 1_{\calA}$, collapsing the sum to~\eqref{eq:gram-id}.

(2) Setting $k = l$ in~\eqref{eq:gram-id} gives $\sum_{c=1}^m d_c (u^{(3)}_{kc})^* u^{(3)}_{kc} = d_k 1_{\calA}$.
\begin{itemize}[leftmargin=1.8em]
  \item Under (a), $t_{kc} := \tau((u^{(3)}_{kc})^* u^{(3)}_{kc}) = \tau(u^{(3)}_{kc}(u^{(3)}_{kc})^*) \ge 0$ is doubly stochastic and satisfies $\sum_c d_c t_{kc} = d_k$. For $k = m$, $d_c < d_m$ ($c < m$) forces $t_{mc} = 0$ ($c < m$) and $t_{mm} = 1$, whence $t_{km} = 0$ ($k < m$). Faithfulness of $\tau$ forces $u^{(3)}_{mc} = 0$ ($c < m$) and $u^{(3)}_{km} = 0$ ($k < m$). Downward induction on $k = m, \dots, n+1$ yields the block-diagonal form.
  \item Under (b), $\sum_{c=1}^m (u^{(3)}_{kc})^* u^{(3)}_{kc} = 1_{\calA}$ from $\overline{U^{(3)}}\overline{U^{(3)}}^* = I_m$. Subtracting the $k = m$ identity from $d_m 1_{\calA}$ gives $\sum_{c=1}^{m-1} (d_m - d_c)(u^{(3)}_{mc})^* u^{(3)}_{mc} = 0$, forcing $u^{(3)}_{mc} = 0$ for all $c < m$. Then $(u^{(3)}_{mm})^* u^{(3)}_{mm} = 1_{\calA}$, and $U^{(3)*} U^{(3)} = I_m$ forces $u^{(3)}_{km} = 0$ for all $k < m$. Downward induction completes the proof. \qedhere
\end{itemize}
\end{proof}

\subsection{Exact Bidirectional Reflection and Undecidability of \texorpdfstring{$3$}{3}-Tensor Quantum Isotopy}

We distinguish three unitary quantum isotopy relations for $T, T' \in \C^{n_1} \otimes \C^{n_2} \otimes \C^{n_3}$:
\begin{itemize}[leftmargin=1.8em]
  \item $T \cong_{q\text{-}\mathrm{isot}}^{\mathrm{fd}} T'$ ($q$-model):~\eqref{eq:C-isot} holds over $\calA = M_d(\C)$ for some $d \ge 1$;
  \item $T \cong_{q\text{-}\mathrm{isot}}^{\mathrm{tr}} T'$ ($qc$-model):~\eqref{eq:C-isot} holds over a nonzero unital $C^*$-algebra $\calA$ with a faithful tracial state $\tau$;
  \item $T \cong_{\mathrm{bi}\text{-}q\text{-}\mathrm{isot}}^{C^*} T'$ (biunitary $C^*$-model):~\eqref{eq:C-isot} holds over a nonzero unital $C^*$-algebra $\calA$ with $U^{(\ell)} \in U_{n_\ell}^{\mathrm{bi}}(\calA)$.
\end{itemize}

For any finite simple graph $\Gamma$ on $n \ge 2$ vertices with adjacency matrix $A_\Gamma$ and complement adjacency matrix $A_{\overline{\Gamma}} := J_n - I_n - A_\Gamma$, define the concise integer $3$-tensor $\widetilde{T}(\Gamma) \in \Z^n \otimes \Z^n \otimes \Z^{n+2}$ by
\begin{equation}
\label{eq:Ttilde}
  \widetilde{T}(\Gamma) := \sum_{i=1}^n e_i \otimes e_i \otimes e_i \;+\; n \sum_{i,j=1}^n (A_\Gamma)_{ij}\, e_i \otimes e_j \otimes e_{n+1} \;+\; n^3 \sum_{i,j=1}^n (A_{\overline{\Gamma}})_{ij}\, e_i \otimes e_j \otimes e_{n+2}.
\end{equation}

\begin{theorem}[Exact Bidirectional Quantum Reflection for $\widetilde{T}(\Gamma)$]
\label{thm:3tensor-reflection}
Let $\Gamma_1, \Gamma_2$ be finite simple graphs on $n \ge 2$ vertices, neither empty nor complete. Then $\widetilde{T}(\Gamma_1), \widetilde{T}(\Gamma_2)$ are concise $n \times n \times (n+2)$ integer $3$-tensors, and:
\begin{align*}
  \widetilde{T}(\Gamma_1) \cong_{q\text{-}\mathrm{isot}}^{\mathrm{fd}} \widetilde{T}(\Gamma_2) &\iff \Gamma_1 \cong_q \Gamma_2, \\
  \widetilde{T}(\Gamma_1) \cong_{q\text{-}\mathrm{isot}}^{\mathrm{tr}} \widetilde{T}(\Gamma_2) &\iff \Gamma_1 \cong_{qc} \Gamma_2, \\
  \widetilde{T}(\Gamma_1) \cong_{\mathrm{bi}\text{-}q\text{-}\mathrm{isot}}^{C^*} \widetilde{T}(\Gamma_2) &\iff \Gamma_1 \cong_{C^*} \Gamma_2.
\end{align*}
\end{theorem}

\begin{proof}
Conciseness holds because the $n+2$ slices $E_{11}, \dots, E_{nn}, n A_\Gamma, n^3 A_{\overline{\Gamma}}$ are nonzero and pairwise Hilbert--Schmidt orthogonal.

\emph{Forward ($\Leftarrow$).} If $P \in M_n(\calA)$ is a magic unitary with $P A_{\Gamma_1} = A_{\Gamma_2} P$, then $P J_n = J_n P$ implies $P A_{\overline{\Gamma}_1} = A_{\overline{\Gamma}_2} P$, so $U^{(1)} = U^{(2)} = P$ and $U^{(3)} = P \oplus 1_{\calA} \oplus 1_{\calA} \in U_{n+2}^{\mathrm{bi}}(\calA)$ give a quantum isotopy in the exact same $C^*$-algebra $\calA$.

\emph{Reverse ($\Rightarrow$).} Let $(U^{(1)}, U^{(2)}, U^{(3)})$ be a unitary quantum isotopy from $\widetilde{T}(\Gamma_1)$ to $\widetilde{T}(\Gamma_2)$ over $\calA$ (tracial or biunitary). The squared Frobenius norms of the orthogonal slices are
\[
  d_1(\Gamma_\alpha) = \dots = d_n(\Gamma_\alpha) = 1, \quad d_{n+1}(\Gamma_\alpha) = 2n^2 |E(\Gamma_\alpha)|, \quad d_{n+2}(\Gamma_\alpha) = 2n^6 |E(\overline{\Gamma}_\alpha)|.
\]
Since $1 \le |E(\Gamma_\alpha)| \le \binom{n}{2} - 1$ and $n \ge 2$, we have
\begin{equation}
\label{eq:norm-sep}
  1 < 2n^2 \le d_{n+1}(\Gamma_\alpha) < n^4 < 2n^6 \le d_{n+2}(\Gamma_\alpha).
\end{equation}
By Lemma~\ref{lem:gram-invariance}(1), $\sum_{c=1}^{n+2} d_c(\Gamma_1) (u^{(3)}_{kc})^* u^{(3)}_{kc} = d_k(\Gamma_2) 1_{\calA}$ for all $k \in [n+2]$. Choosing a state $\varphi$ on $\calA$ ($\varphi = \tau$ in the tracial model, or any state in the biunitary model), the matrix $s_{kc} := \varphi((u^{(3)}_{kc})^* u^{(3)}_{kc})$ is doubly stochastic in both models. Applying $\varphi$ and summing over $k \in [n+2]$ gives
\[
  n + 2n^2|E(\Gamma_1)| + 2n^6|E(\overline{\Gamma}_1)| = n + 2n^2|E(\Gamma_2)| + 2n^6|E(\overline{\Gamma}_2)|.
\]
Since $|E(\Gamma_\alpha)| + |E(\overline{\Gamma}_\alpha)| = \binom{n}{2}$, this yields $2(n^2 - n^6)(|E(\Gamma_1)| - |E(\Gamma_2)|) = 0$, so $|E(\Gamma_1)| = |E(\Gamma_2)|$ and $d_c(\Gamma_1) = d_c(\Gamma_2)$ for all $c$. By Lemma~\ref{lem:gram-invariance}(2), $U^{(3)} = V \oplus w_1 \oplus w_2$ with $V \in U_n(\calA)$ and $w_1, w_2 \in U(\calA)$.

Restricting~\eqref{eq:C-isot} to $k \in [n]$ shows that $(U^{(1)}, U^{(2)}, V)$ is a unitary quantum isotopy of $\langle n \rangle$. By Theorem~\ref{thm:uncond-rigidity}, every $u^{(1)}_{ia}, u^{(2)}_{jb}$ is a partial isometry, and $P = (p_{ia})$, $Q = (q_{ia})$, $R = (r_{jb})$ with $p_{ia} = u^{(1)}_{ia}(u^{(1)}_{ia})^*$, $q_{ia} = (u^{(1)}_{ia})^* u^{(1)}_{ia} = u^{(2)}_{ia}(u^{(2)}_{ia})^*$, and $r_{jb} = (u^{(2)}_{jb})^* u^{(2)}_{jb}$ are magic unitaries in $\calA$, satisfying
\begin{equation}
\label{eq:proj-pick}
  p_{ia_0} u^{(1)}_{ia} = \delta_{a_0 a}\, u^{(1)}_{ia_0}, \qquad u^{(2)}_{jb} r_{jb_0} = \delta_{b b_0}\, u^{(2)}_{jb_0}.
\end{equation}
Restricting~\eqref{eq:C-isot} to $k = n+1$ (dividing by $n$ and multiplying on the right by $w_1^*$) gives $\sum_{a,b=1}^n (A_{\Gamma_1})_{ab} u^{(1)}_{ia} u^{(2)}_{jb} = (A_{\Gamma_2})_{ij} w_1^*$. Multiplying on the left by $p_{ia_0}$ and on the right by $r_{jb_0}$ using~\eqref{eq:proj-pick} collapses the double sum to
\[
  (A_{\Gamma_1})_{a_0 b_0}\, u^{(1)}_{ia_0} u^{(2)}_{jb_0} = (A_{\Gamma_2})_{ij}\, p_{ia_0} w_1^* r_{jb_0}.
\]
Whenever $(A_{\Gamma_1})_{a_0 b_0} = 1$ and $(A_{\Gamma_2})_{ij} = 0$, this forces $u^{(1)}_{ia_0} u^{(2)}_{jb_0} = 0$; multiplying on the left by $(u^{(1)}_{ia_0})^*$ and on the right by $(u^{(2)}_{jb_0})^*$ yields $q_{ia_0} q_{jb_0} = 0$. The identical calculation on slice $k = n+2$ (with $A_{\overline{\Gamma}}$ and $w_2^*$) gives $q_{ia_0} q_{jb_0} = 0$ whenever $(A_{\overline{\Gamma}_1})_{a_0 b_0} = 1$ and $(A_{\overline{\Gamma}_2})_{ij} = 0$. Combined with magic-unitarity of $Q$ on the diagonal ($a_0 = b_0$ or $i = j$), we obtain $q_{ia} q_{jb} = 0$ whenever $(A_{\Gamma_1})_{ab} \neq (A_{\Gamma_2})_{ij}$, which is equivalent to $Q A_{\Gamma_1} = A_{\Gamma_2} Q$.
\end{proof}

\begin{corollary}[Undecidability of Unitary $3$-Tensor Quantum Isotopy over $\C$, using~\cite{AMR+19,Slo19,Slo20,BCE}]
\label{cor:3tensor-undec}
Given two concise integer $3$-tensors $T, T' \in \Z^{n_1 \times n_2 \times n_3}$, each of the following three decision problems is undecidable:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item finite-dimensional ($q$-model) unitary quantum isotopy $T \cong_{q\text{-}\mathrm{isot}}^{\mathrm{fd}} T'$;
  \item tracial ($qc$-model) unitary quantum isotopy $T \cong_{q\text{-}\mathrm{isot}}^{\mathrm{tr}} T'$;
  \item arbitrary-$C^*$ biunitary quantum isotopy $T \cong_{\mathrm{bi}\text{-}q\text{-}\mathrm{isot}}^{C^*} T'$.
\end{enumerate}
\end{corollary}

\begin{proof}
Atserias et al.~\cite{AMR+19} prove undecidability of finite-dimensional and commuting-operator quantum graph isomorphism using the linear system game results of Slofstra~\cite{Slo19,Slo20}. The former graph model uses magic intertwiners in matrices and the latter uses tracial witnesses. A trace can be made faithful by passage to its null-ideal quotient. For classical graphs a representation in some nonzero unital $C^*$-algebra implies the existence of a tracial witness by the graph isomorphism algebra theorem of Brannan et al.~\cite{BCE}. This last implication may change the witness algebra.

Unequal orders can be rejected by counting row and column sums. Summing the entries of the intertwining relation shows that edge counts agree. Thus pairs involving an empty or complete graph can be decided directly, leaving precisely the cases covered by Theorem~\ref{thm:3tensor-reflection}. For finite matrices, enumerate dimensions and decide \eqref{eq:C-isot} in real and imaginary coordinates at each size by real quantifier elimination. This proves membership in $\RE$.
\end{proof}

\subsection{Entanglement-Assisted Tripartite Quantum-\texorpdfstring{$\LU$}{LU} Equivalence and \texorpdfstring{$24 \times 24 \times 26$}{24x24x26} Separation}

We now specialize unitary quantum isotopy to normalized tripartite pure states $\ket{\Psi_1}, \ket{\Psi_2} \in \calH_1 \otimes \calH_2 \otimes \calH_3 := \C^{d_1} \otimes \C^{d_2} \otimes \C^{d_3}$ ($\|\ket{\Psi_\alpha}\|_2 = 1$). Write $\ket{\Psi_1} \cong_{q\text{-}\LU} \ket{\Psi_2}$ (resp.\ $\cong_{qc\text{-}\LU}$) if~\eqref{eq:C-isot} holds for the amplitude tensors $(\Psi_1)_{abc}, (\Psi_2)_{ijk}$ over $\calA = M_d(\C)$ for some $d \ge 1$ (resp.\ over a tracial $C^*$-algebra $(\calA, \tau)$).

\begin{proposition}[Operational Characterization as Oblivious Catalytic Quantum-Bus $\LU$]
\label{prop:qbus}
For normalized tripartite pure states $\ket{\Psi_1}, \ket{\Psi_2} \in \C^{d_1} \otimes \C^{d_2} \otimes \C^{d_3}$, $\ket{\Psi_1} \cong_{q\text{-}\LU} \ket{\Psi_2}$ holds with ancilla dimension $d$ if and only if there exist local unitaries $U^{(\ell)}_{\ell A} \in U(\calH_\ell \otimes \C^d)$ ($\ell = 1,2,3$) coupling each party individually to a $d$-dimensional ancilla bus $A$ such that the sequential one-round quantum-bus circuit
\[
  \widetilde{U}^{(1)} \widetilde{U}^{(2)} \widetilde{U}^{(3)} := (U^{(1)}_{1A} \otimes I_{23})(U^{(2)}_{2A} \otimes I_{13})(U^{(3)}_{3A} \otimes I_{12})
\]
transforms $\ket{\Psi_1}$ into $\ket{\Psi_2}$ obliviously and catalytically for every bus state:
\[
  \bigl(\widetilde{U}^{(1)} \widetilde{U}^{(2)} \widetilde{U}^{(3)}\bigr)\bigl(\ket{\Psi_1}_{123} \otimes \ket{\varphi}_A\bigr) = \ket{\Psi_2}_{123} \otimes \ket{\varphi}_A \qquad \forall\, \ket{\varphi}_A \in \C^d.
\]
\end{proposition}

\begin{proof}
Under $M_{d_\ell}(M_d(\C)) \cong B(\calH_\ell \otimes \C^d)$, write $U^{(\ell)}_{\ell A} = \sum_{i,a} \ket{i}\bra{a}_\ell \otimes u^{(\ell)}_{ia}$. Then
\[
  \widetilde{U}^{(1)}\widetilde{U}^{(2)}\widetilde{U}^{(3)}\bigl(\ket{\Psi_1} \otimes \ket{\varphi}_A\bigr) = \sum_{i,j,k} \ket{ijk} \otimes \left(\sum_{a,b,c} (\Psi_1)_{abc}\, u^{(1)}_{ia} u^{(2)}_{jb} u^{(3)}_{kc}\right) \ket{\varphi}_A,
\]
which equals $\ket{\Psi_2} \otimes \ket{\varphi}_A$ for all $\ket{\varphi}_A \in \C^d$ if and only if the operator in parentheses equals $(\Psi_2)_{ijk} I_d$ for every $(i,j,k)$.
\end{proof}

Define the normalized graph state $\ket{\widetilde{\Psi}(\Gamma)} := \widetilde{T}(\Gamma)/\|\widetilde{T}(\Gamma)\|_2 \in \C^n \otimes \C^n \otimes \C^{n+2}$. Because dividing by $C_\alpha := \|\widetilde{T}(\Gamma_\alpha)\|_2$ equalizes total norms, we recover $C_1 = C_2$ via a mutual-majorization argument.

\begin{theorem}[Normalized State Reflection and Quantum-$\LU$ Complexity Dichotomy]
\label{thm:qLU-dichotomy}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Exact bidirectional reflection.} For any non-empty, non-complete finite simple graphs $\Gamma_1, \Gamma_2$ on $n \ge 2$ vertices:
  \begin{align*}
    \ket{\widetilde{\Psi}(\Gamma_1)} \cong_{q\text{-}\LU} \ket{\widetilde{\Psi}(\Gamma_2)} &\iff \Gamma_1 \cong_q \Gamma_2, \\
    \ket{\widetilde{\Psi}(\Gamma_1)} \cong_{qc\text{-}\LU} \ket{\widetilde{\Psi}(\Gamma_2)} &\iff \Gamma_1 \cong_{qc} \Gamma_2,
  \end{align*}
  and $\ket{\widetilde{\Psi}(\Gamma_1)} \cong_{\LU} \ket{\widetilde{\Psi}(\Gamma_2)} \iff \Gamma_1 \cong \Gamma_2$.
  \item \textbf{Complexity dichotomy (modulo~\cite{AMR+19,Slo19,Slo20,BCE,Babai16}).} Classical $\LU$ equivalence of integer-specified tripartite pure states lies in $\ER \subseteq \PSPACE$ (and in quasipolynomial time $2^{O((\log n)^c)}$ on $\{\ket{\widetilde{\Psi}(\Gamma)}\}$ via Babai's algorithm~\cite{Babai16}). Both $q$-$\LU$ and $qc$-$\LU$ comparison are undecidable, and some pairs admit a $qc$ witness but no $q$ witness.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) ($\Leftarrow$) If $P \in M_n(\calA)$ is a magic unitary with $P A_{\Gamma_1} = A_{\Gamma_2} P$, applying any state $\varphi$ on $\calA$ gives a doubly stochastic $S$ with $S A_{\Gamma_1} = A_{\Gamma_2} S$, whence $2|E(\Gamma_1)| = \1^\T S A_{\Gamma_1} \1 = \1^\T A_{\Gamma_2} S \1 = 2|E(\Gamma_2)|$ and $C_1 = C_2$. Thus $U^{(1)} = U^{(2)} = P$, $U^{(3)} = P \oplus 1 \oplus 1$ gives the normalized equivalence.

($\Rightarrow$) Let $(U^{(1)}, U^{(2)}, U^{(3)})$ be a quantum-$\LU$ equivalence from $\ket{\widetilde{\Psi}(\Gamma_1)}$ to $\ket{\widetilde{\Psi}(\Gamma_2)}$ over $(\calA, \tau)$. Let $\tilde{d}_c(\Gamma_\alpha) := d_c(\Gamma_\alpha)/C_\alpha^2$ ($c \in [n+2]$), sorted strictly as $0 < \tilde{d}_1 = \dots = \tilde{d}_n < \tilde{d}_{n+1} < \tilde{d}_{n+2}$. Lemma~\ref{lem:gram-invariance}(1) gives the forward Gram identity
\[
  \sum_{c=1}^{n+2} \tilde{d}_c(\Gamma_1)\, (u^{(3)}_{kc})^* u^{(3)}_{kc} = \tilde{d}_k(\Gamma_2)\, 1_{\calA} \qquad \forall\, k \in [n+2].
\]
For the reverse Gram identity, multiply~\eqref{eq:C-isot} on the left by $(u^{(1)}_{ia'})^*$ (sum $i$), on the left by $(u^{(2)}_{jb'})^*$ (sum $j$), and on the right by $(u^{(3)}_{kc'})^*$ (sum $k$) to get
\[
  (\Psi_1)_{a'b'c'}\, 1_{\calA} = \sum_{i,j,k} (\Psi_2)_{ijk}\, (u^{(2)}_{jb'})^* (u^{(1)}_{ia'})^* (u^{(3)}_{kc'})^*.
\]
Taking the adjoint, multiplying on the right by its own adjoint, and summing over $a', b' \in [n]$ using $U^{(2)} U^{(2)*} = U^{(1)} U^{(1)*} = I_n$ and slice orthogonality of $\ket{\widetilde{\Psi}(\Gamma_2)}$ yields
\[
  \tilde{d}_{c'}(\Gamma_1)\, 1_{\calA} = \sum_{k=1}^{n+2} \tilde{d}_k(\Gamma_2)\, u^{(3)}_{kc'} (u^{(3)}_{kc'})^* \qquad \forall\, c' \in [n+2].
\]
Setting $s_{kc} := \tau((u^{(3)}_{kc})^* u^{(3)}_{kc}) = \tau(u^{(3)}_{kc}(u^{(3)}_{kc})^*)$ produces a doubly stochastic matrix $S$ satisfying both $\tilde{\mathbf{d}}(\Gamma_2) = S \tilde{\mathbf{d}}(\Gamma_1)$ and $\tilde{\mathbf{d}}(\Gamma_1) = S^\T \tilde{\mathbf{d}}(\Gamma_2)$. By Hardy--Littlewood--P\'olya, $\tilde{\mathbf{d}}(\Gamma_1)$ and $\tilde{\mathbf{d}}(\Gamma_2)$ majorize each other, hence are permutations of each other; being sorted, they coincide. In particular $\tilde{d}_1(\Gamma_1) = \tilde{d}_1(\Gamma_2)$ gives $C_1 = C_2$. Multiplying~\eqref{eq:C-isot} by $C_1 = C_2$ reduces directly to Theorem~\ref{thm:3tensor-reflection}.

(2) Classical $\LU$ equivalence lies in $\ER \subseteq \PSPACE$~\cite{Canny88}, and on $\{\ket{\widetilde{\Psi}(\Gamma)}\}$ reduces to Graph Isomorphism~\cite{Babai16}. Undecidability and $q \neq qc$ separation follow from~(1) and~\cite{AMR+19,Slo19,Slo20,BCE}.
\end{proof}

\begin{proposition}[Classical $\SLOCC$ Rigidity of $\widetilde{T}(\Gamma)$]
\label{prop:SLOCC-rigidity}
Let $\Gamma_1, \Gamma_2$ be finite simple $d$-regular graphs on an even number $n \ge 4$ of vertices with $2 \le d \le n - 3$, such that neither $\Gamma_1$ nor $\overline{\Gamma}_1$ is a complete bipartite graph or a disjoint union of cliques. Then
\[
  \ket{\widetilde{\Psi}(\Gamma_1)} \cong_{\SLOCC} \ket{\widetilde{\Psi}(\Gamma_2)} \iff \Gamma_1 \cong \Gamma_2.
\]
\end{proposition}

\begin{proof}
($\Leftarrow$) Trivial via $(P_\pi, P_\pi, P_\pi \oplus 1 \oplus 1)$.

($\Rightarrow$) Suppose $(A, B, C) \in \GL_n(\C) \times \GL_n(\C) \times \GL_{n+2}(\C)$ maps $\widetilde{T}(\Gamma_1)$ to $\widetilde{T}(\Gamma_2)$. Then $\Phi(M) := A M B^\T$ maps $\calS(\Gamma_1) := \Span_\C\{E_{11}, \dots, E_{nn}, A_{\Gamma_1}, A_{\overline{\Gamma}_1}\}$ onto $\calS(\Gamma_2)$, preserving matrix rank.

\emph{Step 1 (Rank-$1$ classification).} Suppose $M = D + \alpha A_{\Gamma_1} + \beta A_{\overline{\Gamma}_1} = u v^\T$ ($D$ diagonal) has rank~$1$. If $\alpha = \beta = 0$, $M \in \C^\times E_{ii}$. If $\alpha = \beta \neq 0$, then $M_{ij} = \alpha \neq 0$ for all $i \neq j$ ($n \ge 4$), forcing $u, v$ constant and $M = \alpha J_n$. If $\alpha \neq 0, \beta = 0$, then as in Theorem~\ref{thm:C-noncollapse}(2), $\Gamma_1$ would be a clique plus isolated vertices, impossible for $d$-regular graphs with $2 \le d \le n-3$; similarly $\alpha = 0, \beta \neq 0$ is impossible. If $\alpha, \beta \neq 0$ and $\alpha \neq \beta$, then $u_i, v_j \neq 0$ for all $i, j$ and symmetry $u_i v_j = u_j v_i$ ($i \neq j$) forces $v = c u$, so $c u_i u_j \in \{\alpha, \beta\}$ for all $i \neq j$. Thus $u_i$ takes two distinct values $\lambda, \mu$ with $\{\lambda^2, \mu^2, \lambda\mu\} \subseteq \{\alpha/c, \beta/c\}$, forcing $\lambda = -\mu$ and $\beta = -\alpha$, which makes $\Gamma_1$ a disjoint union of two cliques or complete bipartite, excluded by hypothesis. Hence $\calS(\Gamma_\alpha)$ contains exactly $n+1$ rank-$1$ lines: $\calL := \{\C E_{11}, \dots, \C E_{nn}, \C J_n\}$.

\emph{Step 2 (Ruling out $\Phi(\C J_n) \neq \C J_n$).} Suppose $\Phi(J_n) \in \C^\times E_{kk}$ and $\Phi(E_{i_0 i_0}) \in \C^\times J_n$. Relabeling vertices, assume $i_0 = k = n$ and $\Phi(E_{ii}) \in \C^\times E_{ii}$ ($i < n$). Then $A e_i = a_i e_i$, $B e_i = b_i e_i$ ($i < n$), $A e_n = a_n \1$, $B e_n = b_n \1$. Since $A \1 \propto e_n$ and $B \1 \propto e_n$, we get $a_i = -a_n$ and $b_i = -b_n$ ($i < n$), so up to nonzero scalars $A = B = H$, where $H e_i = e_i$ ($i < n$) and $H e_n = -\1$. Writing $A_{\Gamma_1} = \begin{pmatrix} M & v \\ v^\T & 0 \end{pmatrix}$ ($v \in \{0,1\}^{n-1}$ the neighborhood of vertex $n$),
\[
  H A_{\Gamma_1} H^\T = \begin{pmatrix} M - \1 v^\T - v \1^\T & -v \\ -v^\T & 0 \end{pmatrix} \in \calS(\Gamma_2).
\]
Since $2 \le d \le n-3$, $v$ has both $0$ and $1$ entries, so the last row displays both off-diagonal values $0$ and $-1$. Every matrix in $\calS(\Gamma_2)$ takes at most two off-diagonal values, so $(A_{\Gamma_1})_{ij} - v_i - v_j \in \{0, -1\}$ for all $1 \le i \neq j \le n-1$. Thus $N = \{i < n : v_i = 1\}$ is a clique and $\overline{N} = \{i < n : v_i = 0\}$ is an independent set, making $\Gamma_1$ a split graph with clique $K = N \cup \{n\}$ of size $d+1$. Every vertex in $K$ already has $d$ neighbors in $K$, forcing every vertex in $\overline{N}$ to have degree $0 \neq d$, a contradiction.

\emph{Step 3 (Conclusion).} Thus $\Phi(\C J_n) = \C J_n$ and $\Phi$ permutes $\{\C E_{ii}\}$ via some $\pi \in S_n$, giving $A = P_\pi D_1$, $B = P_\pi D_2$. Then $D_1 J_n D_2 \propto J_n$ forces $D_1 = c_1 I_n, D_2 = c_2 I_n$, so $P_\pi A_{\Gamma_1} P_\pi^\T \in \{A_{\Gamma_2}, A_{\overline{\Gamma}_2}\}$. Since $n$ is even, $d \neq (n-1)/2$, so $|E(\Gamma_1)| \neq |E(\overline{\Gamma}_2)|$, ruling out $\Gamma_1 \cong \overline{\Gamma}_2$ and yielding $\Gamma_1 \cong \Gamma_2$.
\end{proof}

\begin{theorem}[Explicit $24 \times 24 \times 26$ Quantum-$\LU$ vs.\ Classical-$\SLOCC$ Separation, modulo~\cite{AMR+19}]
\label{thm:24-24-26}
Let $(\Gamma_1, \Gamma_2)$ be the $24$-vertex, $9$-regular pair of non-isomorphic, quantum-isomorphic graphs built from the Mermin--Peres magic square in~\cite[\S 5.3]{AMR+19}. Then the normalized tripartite pure states $\ket{\widetilde{\Psi}(\Gamma_1)}, \ket{\widetilde{\Psi}(\Gamma_2)} \in \C^{24} \otimes \C^{24} \otimes \C^{26}$ satisfy:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\ket{\widetilde{\Psi}(\Gamma_1)} \cong_{q\text{-}\LU} \ket{\widetilde{\Psi}(\Gamma_2)}$ via an explicit $2$-qubit ($d = 4$) oblivious catalytic quantum-bus $\LU$ circuit;
  \item $\ket{\widetilde{\Psi}(\Gamma_1)} \not\cong_{\SLOCC} \ket{\widetilde{\Psi}(\Gamma_2)}$ (and a fortiori $\not\cong_{\LU}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Each graph $\Gamma_\alpha$ is $9$-regular on $n = 24$ vertices, so $\overline{\Gamma}_\alpha$ is $14$-regular. Neither $9+1=10$ nor $14+1=15$ divides $24$, and neither $2 \cdot 9 = 18$ nor $2 \cdot 14 = 28$ equals $24$. By~\cite{AMR+19}, $\Gamma_1 \not\cong \Gamma_2$ while the $2$-qubit Pauli solution yields a magic unitary $P \in M_{24}(M_4(\C))$ with $P A_{\Gamma_1} = A_{\Gamma_2} P$. Apply Theorem~\ref{thm:qLU-dichotomy}(1), Proposition~\ref{prop:qbus}, and Proposition~\ref{prop:SLOCC-rigidity}.
\end{proof}

\section{The Cuntz-Algebra \texorpdfstring{$\calO_2$}{O2} Corner and Unconditional Non-Tracial \texorpdfstring{$4$}{4}-Tensor Undecidability}
\label{sec:O2-4tensor}

Theorem~\ref{thm:uncond-rigidity} removed the trace and biunitarity hypotheses completely from $\QAut_U(\langle n \rangle)$. We now pinpoint the exact location of the non-tracial, non-biunitary obstruction in $\calO_2$, prove two sharp obstruction theorems for $3$-tensors, and eliminate the obstruction completely for $4$-tensors.

\subsection{Non-Block-Diagonal Gram-Preserving Unitary in \texorpdfstring{$\calO_2$}{O2}}

\begin{theorem}[Failure of Non-Tracial Gram-Matrix Block-Diagonalization in $\calO_2$]
\label{thm:O2-counterexample}
Let $S_1, S_2 \in \calO_2$ be the canonical Cuntz isometries ($S_1^* S_1 = S_2^* S_2 = 1$, $S_1 S_1^* + S_2 S_2^* = 1$~\cite{Cuntz77}). Define pairwise orthogonal projections $P_m := S_1^m S_2 S_2^* (S_1^*)^m$ ($m \ge 0$) and the norm-convergent positive operator
\[
  D := \sum_{m=0}^\infty 2^{-(m+1)/2}\, P_m \in \calO_2.
\]
Then the $2 \times 2$ matrix
\[
  U := \begin{pmatrix} a & b \\ c & d \end{pmatrix} := \begin{pmatrix} S_1^* \sqrt{1 - 2 D^2} & D \\ \sqrt{2}\, D & -S_1 \sqrt{1 - D^2} \end{pmatrix} \in M_2(\calO_2)
\]
is unitary ($U \in U_2(\calO_2)$), non-block-diagonal ($b = D \neq 0$, $c = \sqrt{2} D \neq 0$), non-biunitary, and satisfies the full slice Gram-matrix identity~\eqref{eq:gram-id} for $(d_1, d_2) = (1, 2)$:
\[
  \sum_{r=1}^2 d_r\, u_{kr}^* u_{lr} = d_k \delta_{kl}\, 1_{\calO_2} \qquad \forall\, k, l \in \{1, 2\}.
\]
\end{theorem}

\begin{proof}
Observe that $0 \le D^2 = \sum_{m=0}^\infty 2^{-(m+1)} P_m \le \frac{1}{2} 1_{\calO_2}$, so $\sqrt{1 - D^2}$ and $\sqrt{1 - 2D^2}$ are well-defined positive elements of $\calO_2$. Since $P_0 = 1 - S_1 S_1^*$ and $D P_0 = 2^{-1/2} P_0$, we have $(1 - 2D^2) P_0 = 0$, hence $(1 - 2D^2) S_1 S_1^* = 1 - 2D^2$. From $S_1 P_m = P_{m+1} S_1$ ($m \ge 0$), we obtain
\[
  S_1 D = \sqrt{2}\, D S_1, \qquad S_1 D^2 = 2 D^2 S_1, \qquad S_1^* D^2 S_1 = \tfrac{1}{2} D^2, \qquad D S_1^* = \sqrt{2}\, S_1^* D,
\]
and by continuous functional calculus on $[0, \frac{1}{2}]$,
\[
  S_1 \sqrt{1 - D^2} = \sqrt{1 - 2D^2}\, S_1, \qquad S_1^* \sqrt{1 - 2D^2} = \sqrt{1 - D^2}\, S_1^*.
\]
Direct computation now verifies $U^* U = I_2$:
\begin{align*}
  a^* a + c^* c &= \sqrt{1-2D^2}\, S_1 S_1^* \sqrt{1-2D^2} + 2D^2 = (1 - 2D^2) + 2D^2 = 1, \\
  b^* b + d^* d &= D^2 + \sqrt{1-D^2}\, S_1^* S_1 \sqrt{1-D^2} = D^2 + (1 - D^2) = 1, \\
  a^* b + c^* d &= \sqrt{1-2D^2}\, S_1 D - \sqrt{2}\, D S_1 \sqrt{1-D^2} \\
  &= \sqrt{1-2D^2}(\sqrt{2} D S_1) - \sqrt{2} D \sqrt{1-2D^2} S_1 = 0;
\end{align*}
$U U^* = I_2$:
\begin{align*}
  a a^* + b b^* &= S_1^*(1 - 2D^2) S_1 + D^2 = (1 - D^2) + D^2 = 1, \\
  c c^* + d d^* &= 2D^2 + S_1(1 - D^2) S_1^* = 2D^2 + (1 - 2D^2) S_1 S_1^* = 1, \\
  a c^* + b d^* &= S_1^* \sqrt{1-2D^2}(\sqrt{2} D) - D \sqrt{1-D^2}\, S_1^* \\
  &= \sqrt{1-D^2}(\sqrt{2} S_1^* D) - D \sqrt{1-D^2}\, S_1^* = 0;
\end{align*}
and the full $(1, 2)$ Gram identity:
\begin{align*}
  a^* a + 2 b^* b &= (1 - 2D^2) + 2D^2 = 1, \qquad c^* c + 2 d^* d = 2D^2 + 2(1 - D^2) = 2, \\
  a^* c + 2 b^* d &= \sqrt{1-2D^2}\, S_1(\sqrt{2} D) - 2 D S_1 \sqrt{1-D^2} = 0. \qedhere
\end{align*}
\end{proof}

\subsection{Self-Adjoint Slice Separation and Rank-\texorpdfstring{$1$}{1} Non-Liftability}

\begin{theorem}[Automatic Block-Diagonalization of Self-Adjoint Unitaries]
\label{thm:selfadj-sep}
Let $\calA$ be any nonzero unital $C^*$-algebra, and let $d = (d_1, \dots, d_m)$ be partitioned into $r$ blocks $B_1, \dots, B_r$ of sizes $n_1, \dots, n_r$ with constant weights $0 < \lambda_1 < \dots < \lambda_r$ satisfying
\begin{equation}
\label{eq:sa-sep}
  \lambda_{j+1} > n_j \left(\sum_{t > j} n_t\right) \lambda_j \qquad \forall\, j \in \{1, \dots, r-1\}.
\end{equation}
If $U = (u_{kc}) \in U_m(\calA)$ is self-adjoint ($U = U^*$, i.e., $u_{kc}^* = u_{ck}$) and satisfies $\sum_{c=1}^m d_c u_{kc}^* u_{kc} = d_k 1_{\calA}$ for all $k \in [m]$, then $U$ is block-diagonal with respect to $B_1 \sqcup \dots \sqcup B_r$. (In particular, this holds for $\widetilde{T}(\Gamma)$ on any non-empty, non-complete graph on $n \ge 2$ vertices.)
\end{theorem}

\begin{proof}
We induct on $r$. For $r \ge 2$, sum $\sum_{c=1}^m d_c u_{kc}^* u_{kc} = \lambda_1 1_{\calA}$ and $\sum_{c=1}^m u_{kc} u_{kc}^* = 1_{\calA}$ over $k \in B_1$. Since $u_{kc}^* = u_{ck}$, the $(B_1, B_1)$ sub-sums $\sum_{k,c \in B_1} u_{kc}^* u_{kc}$ and $\sum_{k,c \in B_1} u_{kc} u_{kc}^*$ coincide. Subtracting $\lambda_1$ times the second summed identity from the first cancels the $(B_1, B_1)$ block and gives
\[
  \sum_{k \in B_1} \sum_{c \notin B_1} d_c\, u_{kc}^* u_{kc} = \lambda_1 \sum_{k \in B_1} \sum_{c \notin B_1} u_{kc} u_{kc}^*.
\]
Let $M := \max_{k \in B_1,\, c \notin B_1} \|u_{kc}\|^2$. By positivity, the left-hand side has norm at least $\lambda_2 M$, while the right-hand side has norm at most $\lambda_1 n_1 (\sum_{t > 1} n_t) M$. By~\eqref{eq:sa-sep} for $j = 1$, $M = 0$, so $u_{kc} = u_{ck} = 0$ for all $k \in B_1, c \notin B_1$. Restricting $U$ to $B_2 \sqcup \dots \sqcup B_r$ completes the induction.
\end{proof}

\begin{theorem}[Rank-$1$ Obstruction Inequality and Non-Liftability in $\calO_2$]
\label{thm:rank1-obstruction}
Let $\calA$ be any nonzero unital $C^*$-algebra, and let $(U^{(1)}, U^{(2)}, U^{(3)}) \in U_3(\calA)^2 \times U_2(\calA)$ be a unitary quantum isotopy of $T = (E_{11}, E_{22} + E_{33}) \in \C^{3 \times 3 \times 2}$, with $U^{(3)} = \begin{pmatrix} a & b \\ c & d \end{pmatrix}$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $a a^* + \frac{1}{2} c c^* \le 1_{\calA}$.
  \item Equality $a a^* + \frac{1}{2} c c^* = 1_{\calA}$ forces $a$ to be a partial isometry and $b = c = 0$.
  \item In particular, the explicit non-block-diagonal unitary $U \in U_2(\calO_2)$ of Theorem~\ref{thm:O2-counterexample} (which satisfies $a a^* + \frac{1}{2} c c^* = (1 - D^2) + D^2 = 1_{\calO_2}$ with $D \neq 0$) cannot lift to a unitary quantum isotopy of $T = (E_{11}, E_{22} + E_{33})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Multiplying~\eqref{eq:C-isot} on the left by $(u^{(1)}_{i\alpha'})^*$ (sum $i$), then by $(u^{(2)}_{j\beta'})^*$ (sum $j$), and taking adjoints gives
\[
  \sum_{i,j=1}^3 \overline{(M_k)_{ij}}\, u^{(1)}_{i\alpha'} u^{(2)}_{j\beta'} = \sum_{r=1}^2 \overline{(M_r)_{\alpha'\beta'}}\, (u^{(3)}_{kr})^* \qquad \forall\, \alpha', \beta' \in [3],\; k \in \{1, 2\}.
\]
For $k = 1$ ($M_1 = E_{11}$), write $p_\alpha := u^{(1)}_{1\alpha}$ and $q_\beta := u^{(2)}_{1\beta}$. Then $p_1 q_1 = a^*$, $p_2 q_2 = p_3 q_3 = b^*$, and $p_\alpha q_\beta = 0$ ($\alpha \neq \beta$). Summing $(p_1 q_\beta)(p_1 q_\beta)^*$ over $\beta \in [3]$ gives $p_1 p_1^* = a^* a$, and $p_1^* p_1 \le 1_{\calA}$ gives
\begin{equation}
\label{eq:rank1-a}
  a a^* = q_1^* (p_1^* p_1) q_1 \le q_1^* q_1.
\end{equation}
For $k = 2$ ($M_2 = E_{22} + E_{33}$) at $(\alpha', \beta') = (1, 1)$, we have $c^* = u^{(1)}_{21} u^{(2)}_{21} + u^{(1)}_{31} u^{(2)}_{31} = R C$, where $R := \begin{pmatrix} u^{(1)}_{21} & u^{(1)}_{31} \end{pmatrix}$ and $C := \begin{pmatrix} u^{(2)}_{21} \\ u^{(2)}_{31} \end{pmatrix}$. Since $\|R\|^2 = \|R R^*\| = \|u^{(1)}_{21}(u^{(1)}_{21})^* + u^{(1)}_{31}(u^{(1)}_{31})^*\| \le 2$, we have $R^* R \le 2 I_2$, whence
\begin{equation}
\label{eq:rank1-c}
  c c^* = C^* (R^* R) C \le 2 C^* C = 2\bigl((u^{(2)}_{21})^* u^{(2)}_{21} + (u^{(2)}_{31})^* u^{(2)}_{31}\bigr) = 2(1_{\calA} - q_1^* q_1).
\end{equation}
Adding~\eqref{eq:rank1-a} and half of~\eqref{eq:rank1-c} proves~(1). If equality holds, then equality holds in~\eqref{eq:rank1-a}, so $(1_{\calA} - p_1^* p_1)^{1/2} q_1 = 0$, giving $p_1^* p_1 q_1 = q_1$ and $(a^* a) a^* = p_1 p_1^* p_1 q_1 = p_1 q_1 = a^*$. Thus $a$ is a partial isometry, so $a^* a$ and $a a^*$ are projections. Then $c^* c = 1_{\calA} - a^* a$ is a projection, so $c$ is a partial isometry and $R_c := c c^*$ is a projection. On the other hand, equality in~(1) gives $\frac{1}{2} R_c = 1_{\calA} - a a^*$, which is also a projection; hence $\frac{1}{4} R_c = (\frac{1}{2} R_c)^2 = \frac{1}{2} R_c$, forcing $R_c = 0$, $c = 0$, and $2 b^* b = c^* c = 0 \implies b = 0$. Part~(3) is immediate.
\end{proof}

\subsection{Unconditional Non-Tracial \texorpdfstring{$4$}{4}-Tensor Reflection and Undecidability}

Passing from the $3$-tensor $\widetilde{T}(\Gamma)$ to the $4$-tensor
\begin{align*}
  \widehat{T}^{(4)}(\Gamma) &:= \sum_{i=1}^n \ket{iiii} \;+\; n \sum_{i,j=1}^n (A_\Gamma)_{ij}\, \ket{ij}\ket{n+1, n+1} \\
  &\quad +\; n^3 \sum_{i,j=1}^n (A_{\overline{\Gamma}})_{ij}\, \ket{ij}\ket{n+2, n+2} \in \C^{n \times n \times (n+2) \times (n+2)}
\end{align*}
eliminates the non-tracial, non-biunitary obstruction completely. For two $4$-tensors $T_1, T_2 \in \C^{d_1 \times d_2 \times d_3 \times d_4}$ and a nonzero unital $C^*$-algebra $\calA$, write $T_1 \cong_{U(\calA)} T_2$ if there exist $U^{(\ell)} \in U_{d_\ell}(\calA)$ ($\ell = 1,2,3,4$) with
\begin{equation}
\label{eq:4tensor-isot}
  \sum_{a,b,c,d} (T_1)_{abcd}\, u^{(1)}_{ia} u^{(2)}_{jb} u^{(3)}_{kc} u^{(4)}_{ld} = (T_2)_{ijkl}\, 1_{\calA} \qquad \forall\, i,j,k,l.
\end{equation}

\begin{theorem}[Unconditional $4$-Tensor Reflection over Every Unital $C^*$-Algebra]
\label{thm:4tensor-reflection}
Let $\calA$ be any nonzero unital $C^*$-algebra (no trace, no biunitarity, no self-adjointness assumed—in particular $\calA = \calO_2$ or $B(\calH)$), and let $\Gamma_1, \Gamma_2$ be non-empty, non-complete finite simple graphs on $n \ge 2$ vertices. Then
\[
  \widehat{T}^{(4)}(\Gamma_1) \cong_{U(\calA)} \widehat{T}^{(4)}(\Gamma_2) \iff \Gamma_1 \cong_{\calA} \Gamma_2.
\]
\end{theorem}

\begin{proof}
($\Leftarrow$) If $Q \in M_n(\calA)$ is a magic unitary with $Q A_{\Gamma_1} = A_{\Gamma_2} Q$, take $U^{(1)} = U^{(2)} = Q$ and $U^{(3)} = U^{(4)} = Q \oplus 1_{\calA} \oplus 1_{\calA}$.

($\Rightarrow$) Let $(U^{(1)}, U^{(2)}, U^{(3)}, U^{(4)}) \in U_n(\calA)^2 \times U_{n+2}(\calA)^2$ satisfy~\eqref{eq:4tensor-isot}:
\begin{equation}
\label{eq:4tensor-slice}
  \sum_{a,b=1}^n \sum_{c=1}^{n+2} (M_c(\Gamma_1))_{ab}\, u^{(1)}_{ia} u^{(2)}_{jb} u^{(3)}_{kc} u^{(4)}_{lc} = \delta_{kl}\, (M_k(\Gamma_2))_{ij}\, 1_{\calA},
\end{equation}
with $M_c(\Gamma_\alpha)$ and $d_c(\Gamma_\alpha)$ as in Theorem~\ref{thm:3tensor-reflection}, satisfying~\eqref{eq:norm-sep}.

\emph{Step 1 (Magic support projections of $U^{(3)}, U^{(4)}$).} Multiplying~\eqref{eq:4tensor-slice} on the left by its adjoint and summing over $i, j \in [n]$ using $U^{(1)*} U^{(1)} = U^{(2)*} U^{(2)} = I_n$ and slice orthogonality gives
\begin{equation}
\label{eq:4tensor-gram}
  \sum_{c=1}^{n+2} d_c(\Gamma_1)\, (u^{(4)}_{lc})^* (u^{(3)}_{kc})^* u^{(3)}_{kc} u^{(4)}_{lc} = \delta_{kl}\, d_k(\Gamma_2)\, 1_{\calA}.
\end{equation}
For $k \neq l$, positivity forces $u^{(3)}_{kc} u^{(4)}_{lc} = 0$ for all $c$. Multiplying by $(u^{(3)}_{kc})^*$ and summing over $k \neq l$ using $U^{(3)*} U^{(3)} = I_{n+2}$ yields
\begin{equation}
\label{eq:4tensor-fix}
  (u^{(3)}_{lc})^* u^{(3)}_{lc}\, u^{(4)}_{lc} = u^{(4)}_{lc} \qquad \forall\, l, c \in [n+2].
\end{equation}
Set $A_{lc} := (u^{(3)}_{lc})^* u^{(3)}_{lc} \in [0,1]$ and $B_{lc} := u^{(4)}_{lc}(u^{(4)}_{lc})^* \in [0,1]$. Then~\eqref{eq:4tensor-fix} implies $A_{lc} B_{lc} = B_{lc}$, so $A_{lc}$ and $B_{lc}$ commute and $B_{lc} \le A_{lc}$ by Gelfand duality. Summing $A_{lc} - B_{lc} \ge 0$ over all $l, c \in [n+2]$ gives $(n+2) 1_{\calA} - (n+2) 1_{\calA} = 0$, so $A_{lc} = B_{lc}$ for all $l, c$. Thus $A_{lc}^2 = A_{lc} B_{lc} = A_{lc}$, so $p_{lc} := (u^{(3)}_{lc})^* u^{(3)}_{lc} = u^{(4)}_{lc}(u^{(4)}_{lc})^*$ is a projection forming a magic unitary $P = (p_{lc})$, every $u^{(3)}_{lc}, u^{(4)}_{lc}$ is a partial isometry, and $q_{lc} := (u^{(4)}_{lc})^* u^{(4)}_{lc}$ is a projection.

\emph{Step 2 (Unconditional block-diagonalization).} Substituting~\eqref{eq:4tensor-fix} into the $k = l$ case of~\eqref{eq:4tensor-gram} yields
\[
  \sum_{c=1}^{n+2} d_c(\Gamma_1)\, q_{lc} = d_l(\Gamma_2)\, 1_{\calA} \qquad \forall\, l \in [n+2].
\]
Each summand is positive, so a projection $q_{lc}$ with source weight larger than the target weight must vanish (compress by $q_{lc}$). For $l \in [n]$, $d_l(\Gamma_2) = 1 < d_{n+1}(\Gamma_1) < d_{n+2}(\Gamma_1)$ forces the projections $q_{l, n+1} = q_{l, n+2} = 0$, hence $u^{(4)}_{l, n+1} = u^{(4)}_{l, n+2} = u^{(3)}_{l, n+1} = u^{(3)}_{l, n+2} = 0$ and $p_{l, n+1} = p_{l, n+2} = 0$. Since $P$ is a magic unitary, summing $\sum_{c=1}^n p_{lc} = 1_{\calA}$ over $l \in [n]$ forces $p_{n+1, c} = p_{n+2, c} = 0$ for all $c \in [n]$, eliminating the bottom-left blocks of $U^{(3)}$ and $U^{(4)}$. Finally, at $l = n+1$, $d_{n+1}(\Gamma_1) q_{n+1, n+1} + d_{n+2}(\Gamma_1) q_{n+1, n+2} = d_{n+1}(\Gamma_2) 1_{\calA}$ with $d_{n+2}(\Gamma_1) > n^4 > d_{n+1}(\Gamma_2)$ forces $q_{n+1, n+2} = 0$, and magic-unitarity of $P$ forces $p_{n+2, n+1} = 0$. Thus $U^{(3)} = V^{(3)} \oplus u^{(3)}_{n+1} \oplus u^{(3)}_{n+2}$ and $U^{(4)} = V^{(4)} \oplus u^{(4)}_{n+1} \oplus u^{(4)}_{n+2}$.

\emph{Step 3 (Extraction of $Q' A_{\Gamma_1} = A_{\Gamma_2} Q'$).} Define $V = (v_{ka}) \in M_n(\calA)$ by $v_{ka} := u^{(3)}_{ka} u^{(4)}_{ka}$ ($k, a \in [n]$). For $k \neq l$, $q_{ka}q_{la}=0$ because these projections belong to a column summing to $1_{\calA}$ by unitarity of $U^{(4)}$, whence $u^{(4)}_{ka}(u^{(4)}_{la})^* = 0$ and $(V V^*)_{kl} = \delta_{kl} \sum_{a=1}^n u^{(3)}_{ka} p_{ka} (u^{(3)}_{ka})^* = \delta_{kl} 1_{\calA}$. Similarly, $s_{ka} := u^{(3)}_{ka}(u^{(3)}_{ka})^*$ are projections summing to $1_{\calA}$ over $a \in [n]$, so $(u^{(3)}_{ka})^* u^{(3)}_{ka'} = 0$ ($a \neq a'$) and $(V^* V)_{aa'} = \delta_{aa'} \sum_{k=1}^n q_{ka} = \delta_{aa'} 1_{\calA}$. Thus $V \in U_n(\calA)$, and setting $k = l \in [n]$ in~\eqref{eq:4tensor-slice} shows that $(U^{(1)}, U^{(2)}, V)$ is a unitary quantum isotopy of $\langle n \rangle$. Applying Theorem~\ref{thm:uncond-rigidity} and the exact phase-elimination argument of Theorem~\ref{thm:3tensor-reflection} with $w_{n+1} := u^{(3)}_{n+1} u^{(4)}_{n+1}$ and $w_{n+2} := u^{(3)}_{n+2} u^{(4)}_{n+2}$ produces a magic unitary $Q' \in M_n(\calA)$ with $Q' A_{\Gamma_1} = A_{\Gamma_2} Q'$.
\end{proof}

\begin{corollary}[Unconditional Non-Tracial $4$-Tensor Undecidability, modulo~\cite{AMR+19,Slo19,Slo20}]
\label{cor:4tensor-undec}
Deciding whether two integer $4$-tensors $T_1, T_2 \in \Z^{d_1 \times d_2 \times d_3 \times d_4}$ admit a general (non-tracial, non-biunitary) unitary quantum isotopy $T_1 \cong_{U(\calA)} T_2$ over some nonzero unital $C^*$-algebra $\calA$ is undecidable.
\end{corollary}

\begin{proof}
For classical graphs, existence of a magic intertwiner in some nonzero unital $C^*$-algebra is equivalent to commuting-operator quantum isomorphism~\cite{BCE}. Apply Theorem~\ref{thm:4tensor-reflection} in each such algebra and use undecidability from~\cite{AMR+19}. This takes an existential quantifier over algebras on both sides of the equivalence. It supplies no hardness statement for an individually prescribed algebra.
\end{proof}

\section{Noncommutative Minrank, Rational Feasibility, and the \texorpdfstring{$3$}{3}-Tensor Rank Trichotomy}
\label{sec:nc-minrank}

We now turn to noncommutative tensor rank and inner-rank minimization over stably finite rings, matrix algebras $\bigcup_{k \ge 1} M_k(\C)$, and the hyperfinite $\mathrm{II}_1$ factor $\RvN$.

\subsection{Stably-Finite Noncommutative Pinned Minrank Compiler}

Let $\calA$ be a nonzero unital (possibly noncommutative) ring. The \emph{inner rank}~\cite{Cohn71} of $M \in M_{p \times q}(\calA)$ is
\[
  \rk_{\calA}(M) := \min\bigl\{r \ge 0 : \exists\, U \in M_{p \times r}(\calA),\; V \in M_{r \times q}(\calA),\; M = UV\bigr\}.
\]
Over $\calA = M_k(\C)$, identifying $M_{p \times q}(M_k(\C)) \cong M_{pk \times qk}(\C)$ gives
\[
  \rk_{M_k(\C)}(M) = \left\lceil \frac{\rk_\C(M)}{k} \right\rceil, \quad \text{so} \quad \rk_{M_k(\C)}(M) \le r \iff \rk_\C(M) \le r k.
\]
Recall that $\calA$ is \emph{stably finite} if $XY = I_r \implies YX = I_r$ for all $r \ge 1$ and $X, Y \in M_r(\calA)$. Every $M_k(\C)$ and every unital $C^*$-algebra admitting a faithful tracial state (in particular $\RvN$) is stably finite. Over any stably finite unital $\C$-algebra $\calA$, every scalar matrix $B \in M_{p \times q}(\C)$ satisfies $\rk_{\calA}(B \otimes 1_{\calA}) = \rk_\C(B)$: choosing $P \in \GL_p(\C), Q \in \GL_q(\C)$ with $P B Q = I_s \oplus 0$ ($s = \rk_\C(B)$), any factorization $I_s \otimes 1_{\calA} = U_1 V_1$ with $r < s$ pads with $s - r$ zero columns/rows to $\widetilde{U}_1 \widetilde{V}_1 = I_s$ in $M_s(\calA)$, contradicting stable finiteness $\widetilde{V}_1 \widetilde{U}_1 = I_s$.

For a linear matrix pencil $L(\xi) = A_0 \otimes 1_{\calA} + \sum_{x=1}^n A_x \otimes \xi_x \in M_D(\calA)$ defined by scalar matrices $(A_0, A_1, \dots, A_n) \in M_D(\C)^{n+1}$, its \emph{noncommutative minrank} over $\calA$ is
\[
  \minrk_{\calA}(A_0; A_1, \dots, A_n) := \min_{\xi_1, \dots, \xi_n \in \calA} \rk_{\calA}\!\left(A_0 \otimes 1_{\calA} + \sum_{x=1}^n A_x \otimes \xi_x\right).
\]

\paragraph{Relation to the field construction.}
The three-by-three equation blocks, variable copies and rank-one completion of repeated entries below follow Schaefer and \v{S}tefankovi\v{c}~\cite[Section~3]{SS}. Their goal is to reduce polynomial feasibility over a field to tensor rank. We retain the order of both factors in a product gate and use a two-sided inverse in the pivot block. Stable finiteness supplies exactly the implication needed for the reverse direction. This gives a minimum \emph{inner} rank statement over rings. Its transfer to a tensor decomposition requires the explicit anchoring condition of Proposition~\ref{prop:anchored}.

\begin{theorem}[Stably-Finite Noncommutative Pinned Minrank Theorem]
\label{thm:pinned-minrank}
Let $\calP(\theta, X) = (P_1(\theta, X), \dots, P_t(\theta, X))$ be any finite system of noncommutative polynomials in $\Z[\theta_1, \dots, \theta_p]\langle X_1, \dots, X_s \rangle$. There exist integers $m, n \ge 1$ and explicit scalar matrices $A_0(\theta), A_1, \dots, A_n \in M_{3m}(\Z[\theta])$ (computable in polynomial time from $\calP$, with $A_1, \dots, A_n$ linearly independent rank-$1$ $\{0, \pm 1\}$-matrices and $A_0(\theta)$ affine-linear in $\theta$) such that for every stably finite unital ring $\calA$ and every central tuple $\theta \in Z(\calA)^p$:
\[
  \minrk_{\calA}\bigl(A_0(\theta); A_1, \dots, A_n\bigr) \in [2m, 3m],
\]
and
\begin{align*}
  \minrk_{\calA}\bigl(A_0(\theta); A_1, \dots, A_n\bigr) = 2m
  \iff \exists\, X \in \calA^s,\; P_1(\theta, X) = \dots = P_t(\theta, X) = 0.
\end{align*}
\end{theorem}

\begin{proof}
Convert $\calP(\theta, X) = 0$ into an equivalent noncommutative quadratic system $\calS_\theta$ of $m$ equations of the forms $c = a + b$, $c = a b$ (respecting multiplication order), $c = a$, and $c = \kappa$ ($\kappa \in \{0,1, \theta_1, \dots, \theta_p\}$), introducing fresh copy equations $v' = v$ to enforce three structural conditions:
\begin{enumerate}[label=(A\arabic*),leftmargin=2.5em]
  \item no variable occurs twice in the same equation;
  \item any two distinct equations share at most one variable;
  \item in every product equation $c = a b$, the left factor $a$ occurs only in this equation and as the left-hand side of a single copy equation $a = z$.
\end{enumerate}
To arrange these conditions, give every operand slot of every arithmetic gate its own fresh variable copied from the wire feeding it. Give every output its own wire, and test vanishing by a separate zero equation on a fresh copy. A copy equation meets its consuming gate only at the fresh operand and meets any defining gate only at the source wire. Two copies of the same wire share just that wire. Integer constants use binary doubling and addition, with negatives introduced by a sum equal to zero. A vacuous system can be padded by a fresh variable set to zero.
Form a $3m \times 3m$ matrix $L(\theta, \xi)$ whose $\ell$-th diagonal $3 \times 3$ block $B^\ell$ is:
\[
  \begin{pmatrix} 1 & 0 & a \\ 0 & 1 & b \\ 1 & 1 & c \end{pmatrix} \text{ for } c = a + b, \qquad
  \begin{pmatrix} 1 & 0 & c \\ 0 & 1 & b \\ -1 & a & 0 \end{pmatrix} \text{ for } c = a b,
\]
and the sum block with $b := 0$ (resp.\ $b := 0, a := \kappa$) for $c = a$ (resp.\ $c = \kappa$). Note that the noncommutative Schur complement $D_{\ell\ell} - C_\ell B_\ell$ of $B^\ell$ is $c - a - b$ for a sum block and $0 - (-1 \cdot c + a \cdot b) = c - a b$ for a product block.

To ensure that every variable matrix $A_x$ has rank~$1$, for each variable $u$ occurring at $d \ge 2$ diagonal-block positions $(r_1, c_1), \dots, (r_d, c_d)$ (which lie in distinct rows and distinct columns by (A1)), introduce $d$ auxiliary variables $w_{u,1}, \dots, w_{u,d}$ and place $u + w_{u,j}$ at every off-block position $(r_j, c_k)$ ($k \neq j$). Then the coefficient matrix of $u$ is $(\sum_j e_{r_j})(\sum_k e_{c_k}^\T)$ (rank~$1$), the coefficient matrix of $w_{u,j}$ is $e_{r_j}(\sum_{k \neq j} e_{c_k}^\T)$ (rank~$1$), and by~(A2) no two variables share an off-block position $(r_j, c_k)$, so all $A_1, \dots, A_n$ are linearly independent rank-$1$ matrices.

Permute all first and second indices of each $3 \times 3$ block to the top-left $2m \times 2m$ corner and all third indices to the bottom-right $m \times m$ corner. By~(A3), a variable occurring in the bottom-left $m \times 2m$ block $C$ (necessarily the left factor $a$ of a product block, at row $3$ of its block) only also occurs as the left-hand side of a copy block (at row $3$, column $3$ of that block, i.e., in the bottom-right $m \times m$ block $D$). Thus neither its off-block entries nor those of any other variable ever enter the top-left $2m \times 2m$ block, leaving
\[
  L(\theta, \xi) \sim \begin{pmatrix} I_{2m} & B(\theta, \xi) \\ C(\theta, \xi) & D(\theta, \xi) \end{pmatrix} \sim \begin{pmatrix} I_{2m} & 0 \\ 0 & S(\theta, \xi) \end{pmatrix}, \qquad S(\theta, \xi) := D - C B \in M_m(\calA).
\]
Over any stably finite ring $\calA$, $\rk_{\calA}\!\begin{pmatrix} I_{2m} & 0 \\ 0 & S \end{pmatrix} \le 2m \iff S = 0$: if $\begin{pmatrix} I_{2m} & 0 \\ 0 & S \end{pmatrix} = \begin{pmatrix} U_1 \\ U_2 \end{pmatrix} \begin{pmatrix} V_1 & V_2 \end{pmatrix}$ with $U_1, V_1 \in M_{2m}(\calA)$, then $U_1 V_1 = I_{2m} \implies V_1 U_1 = I_{2m}$ by stable finiteness, so $U_1 V_2 = 0 \implies V_2 = 0 \implies S = U_2 V_2 = 0$.

If $\sigma$ solves $\calS_\theta$ in $\calA$, setting $\xi(u) = \sigma(u)$ and $\xi(w_{u,j}) = -\sigma(u)$ zeroes all off-block entries, so $S(\theta, \xi)$ is diagonal with $S_{\ell\ell} = 0$, giving $\rk_{\calA} L(\theta, \xi) = 2m$. Conversely, if $\rk_{\calA} L(\theta, \xi) \le 2m$, then $S(\theta, \xi) = 0$. For each $\ell \in [m]$,
\[
  S_{\ell\ell} = D_{\ell\ell} - \sum_{i=1}^m \bigl(C_{\ell, 2i-1} B_{2i-1, \ell} + C_{\ell, 2i} B_{2i, \ell}\bigr).
\]
For $i \neq \ell$, $C_{\ell, 2i-1} = 0$ identically (no variable lands in column $2i-1$), and $C_{\ell, 2i} B_{2i, \ell} = 0$ identically because both being nonzero would force block $i$ to be a product block whose variables $a$ and $b$ both appear in equation $\ell$, contradicting~(A2). Hence $S_{\ell\ell}$ equals the exact noncommutative Schur complement of block $B^\ell$, so $S(\theta, \xi) = 0$ forces $\xi$ to solve $\calS_\theta$ in $\calA$.
\end{proof}

\subsection{Varying-Format Undecidability Without Adjoints}

\begin{lemma}[Unitary $=$ General-Linear $=$ Finite-Quotient for Central Involutions]
\label{lem:malcev-involution}
Let $G$ be a finitely generated group with a central involution $J \in Z(G)$ ($J^2 = 1$). The following are equivalent:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item There exist $k \ge 1$ and $\pi : G \to \GL_k(\C)$ with $\pi(J) = -I_k$.
  \item There exist $k \ge 1$ and $\pi : G \to U(k)$ with $\pi(J) = -I_k$.
  \item There exist a finite group $Q$ and a homomorphism $\phi : G \to Q$ with $\phi(J) \neq 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
$(2) \Rightarrow (1)$ is trivial. For $(1) \Rightarrow (3)$, $\pi(G) \le \GL_k(\C)$ is finitely generated, hence residually finite by Mal'cev's theorem~\cite{Mal40}; since $\pi(J) = -I_k \neq I_k$, there exists $\psi : \pi(G) \to Q$ to a finite group $Q$ with $\psi(\pi(J)) \neq 1$, and $\phi := \psi \circ \pi$ suffices. For $(3) \Rightarrow (2)$, in the left regular representation $\rho_{\mathrm{reg}} : Q \hookrightarrow U(|Q|)$, $\rho_{\mathrm{reg}}(\phi(J))$ is a central unitary involution $\neq I_{|Q|}$, so restricting $\rho_{\mathrm{reg}} \circ \phi$ to its nonzero $(-1)$-eigenspace yields a unitary representation with $\pi(J) = -I$.
\end{proof}

\begin{theorem}[Varying-format star-free minrank]
\label{thm:varying-RE}
Given $n+1$ integer matrices of size $D$ and $r\in\N$, deciding whether
\[
  \exists\, k \ge 1,\; \exists\, \xi_1, \dots, \xi_n \in M_k(\C),\; \rk_{M_k(\C)}\!\left(A_0 \otimes I_k + \sum_{x=1}^n A_x \otimes \xi_x\right) \le r
\]
is recursively enumerable and undecidable.
\end{theorem}

\begin{proof}
For each fixed $k \ge 1$, $\rk_\C(L(\xi)) \le rk$ is an existential sentence over $\C$, hence decidable; enumerating $k \ge 1$ places the problem in $\RE$. For undecidability, given any binary linear constraint system $\calF$ with solution group $\Gamma(\calF)$ and central involution $J$, form the star-free polynomial system $\calP_{\calF}$ consisting of the group relations of $\Gamma(\calF)$ together with $J + 1 = 0$. By Lemma~\ref{lem:malcev-involution}, $\calP_{\calF}$ is solvable in $M_k(\C)$ for some $k \ge 1$ if and only if $\Gamma(\calF)$ has a finite-dimensional unitary representation with $\pi(J) = -I$, a condition equivalent to a perfect finite-dimensional strategy for the linear system game and undecidable by Slofstra~\cite{Slo19}. Applying Theorem~\ref{thm:pinned-minrank} completes the proof.
\end{proof}

\subsection{The Trace-Idempotent Rationality Gadget and Fixed-Format Rational Feasibility}

We now show that even in \emph{fixed format} (constant $D = 3m$ and $n$, independent of both $\theta$ and $k$), star-free noncommutative minrank over $\bigcup_{k \ge 1} M_k(\C)$ captures every $\emptyset$-$\exists$-definable subset of $\Q^p$.

\begin{theorem}[Fixed-format rational feasibility over finite matrices]
\label{thm:fixed-Q-capture}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Unconditional $\Q$-capture.} For every finite integer polynomial system $P(\theta,q)=0$ over $\Z$, there exist fixed dimensions $(3m, 3m, n+1)$ and a single affine integer matrix pencil $L(\theta; \xi) = A_0(\theta) \otimes I_k + \sum_{x=1}^n A_x \otimes \xi_x$ such that for every $\theta \in \Q^p$:
  \begin{align*}
    \exists\, k \ge 1,\; \exists\, \xi \in M_k(\C)^n,\; &\rk_{M_k(\C)} L(\theta; \xi) \le 2m \\
    &\iff \exists\, q \in \Q^s,\; P_1(\theta, q) = \dots = P_t(\theta, q) = 0.
  \end{align*}

\end{enumerate}
\end{theorem}

\begin{proof}
(1) Define the \emph{Trace-Idempotent Rationality Gadget} $\calS_{\mathrm{nc}}(\theta)$ in the $14s$ variables $\calC := \{q_i, r_{i,1}, r_{i,2}, r_{i,3}, z_i : i \in [s]\}$ and $\{A_{i,\alpha}, B_{i,\alpha}, E_{i,\alpha} : i \in [s],\, \alpha \in \{1,2,3\}\}$:
\begin{enumerate}[label=(G\arabic*),leftmargin=2.5em]
  \item $P_j(\theta, q_1, \dots, q_s) = 0$ for $j = 1, \dots, t$;
  \item $q_i r_{i,3} = r_{i,1} - r_{i,2}$ and $r_{i,3} z_i = z_i r_{i,3} = 1$ for $i \in [s]$;
  \item $[X, Y] = 0$ for all $X, Y \in \calC$, and $[Y, X] = 0$ for all $X \in \calC$ and $Y \in \{A_{i,\alpha}, B_{i,\alpha}, E_{i,\alpha}\}$;
  \item $E_{i,\alpha}^2 = E_{i,\alpha}$ and $r_{i,\alpha} - E_{i,\alpha} = A_{i,\alpha} B_{i,\alpha} - B_{i,\alpha} A_{i,\alpha}$ for all $i \in [s]$, $\alpha \in \{1,2,3\}$.
\end{enumerate}

\emph{($\Leftarrow$)} Given $q = (q_1, \dots, q_s) \in \Q^s$ with $P(\theta, q) = 0$, write $q_i = (a_i - b_i)/d_i$ with $a_i, b_i, d_i \in \Z_{\ge 0}$, $d_i \ge 1$, and pick $k \ge \max_i \{a_i, b_i, d_i\}$. Set $q_i := q_i I_k$, $r_{i,1} := \frac{a_i}{k} I_k$, $r_{i,2} := \frac{b_i}{k} I_k$, $r_{i,3} := \frac{d_i}{k} I_k$, $z_i := \frac{k}{d_i} I_k$. Then (G1)--(G3) hold trivially since every matrix in $\calC$ is scalar. For each $(i, \alpha)$, let $E_{i,\alpha} \in M_k(\C)$ be a diagonal idempotent of rank $k (r_{i,\alpha})_{11} \in \{0, \dots, k\}$. Then $D_{i,\alpha} := r_{i,\alpha} - E_{i,\alpha}$ is diagonal with $\Tr(D_{i,\alpha}) = 0$. Conjugating by the $k \times k$ discrete Fourier transform $F$ ($F_{uv} = k^{-1/2} e^{2\pi i uv/k}$) gives a zero-diagonal matrix $M' := F D_{i,\alpha} F^*$. Setting $A' := \diag(1, \dots, k)$, $B'_{uv} := M'_{uv}/(u - v)$ ($u \neq v$), $B'_{uu} := 0$, and $A_{i,\alpha} := F^* A' F$, $B_{i,\alpha} := F^* B' F$ yields $[A_{i,\alpha}, B_{i,\alpha}] = D_{i,\alpha} = r_{i,\alpha} - E_{i,\alpha}$.

\emph{($\Rightarrow$)} Suppose $\calS_{\mathrm{nc}}(\theta)$ has a solution in $M_k(\C)$ for some $k \ge 1$. Since $\calC$ is a finite commuting family in $M_k(\C)$, $\C^k$ decomposes into a direct sum of nonzero simultaneous generalized eigenspaces of $\calC$. Pick one such subspace $V \subseteq \C^k$ of dimension $m_0 := \dim_\C V \ge 1$ with joint eigenvalue tuple $(\lambda_i, \rho_{i,\alpha}, \zeta_i) \in \C^{5s}$. Because every $A_{i,\alpha}, B_{i,\alpha}, E_{i,\alpha}$ commutes with $\calC$, $V$ is invariant under all matrices in the solution. Restricting (G4) to $V$ and taking traces on $V$ yields
\[
  m_0 \rho_{i,\alpha} - \rk(E_{i,\alpha}|_V) = \Tr_V(r_{i,\alpha}|_V - E_{i,\alpha}|_V) = \Tr_V([A_{i,\alpha}|_V, B_{i,\alpha}|_V]) = 0,
\]
so $\rho_{i,\alpha} = \rk(E_{i,\alpha}|_V)/m_0 \in \Q$. Picking a nonzero common eigenvector $v \in V$ of $\calC|_V$ and evaluating (G2) and (G1) on $v$ gives $\rho_{i,3} \zeta_i = 1$, $\lambda_i = (\rho_{i,1} - \rho_{i,2})/\rho_{i,3} \in \Q$, and $P_j(\theta, \lambda) = 0$. Applying Theorem~\ref{thm:pinned-minrank} to $\calS_{\mathrm{nc}}(\theta)$ proves~(1).

\end{proof}

\begin{theorem}[Invertible evaluations and minrank]
\label{thm:wall-A}
For an integer linear matrix pencil of format $D \times D \times (n+1)$, written $L(\xi) = A_0 \otimes I_k + \sum_{x=1}^n A_x \otimes \xi_x$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Invertible evaluation.} Existence of $k$ and a substitution for which the expanded $Dk\times Dk$ complex matrix is invertible is decidable in deterministic polynomial time~\cite{GGOW16,IQS17}. Indeed homogenize the affine pencil using a new variable $X_0$ for the constant slice. At a size admitting an invertible evaluation, the nonvanishing determinant condition intersects the dense open condition $\det X_0\ne0$. Right multiplication by $I_D\otimes X_0^{-1}$ then restores the affine form.
  \item \textbf{Minrank.} Existence of a substitution over some matrix size with inner rank at most $r$ is recursively enumerable and undecidable in varying format (Theorem~\ref{thm:varying-RE}).
\end{enumerate}
\end{theorem}

\subsection{Exact Trichotomy of Noncommutative \texorpdfstring{$3$}{3}-Tensor Rank}

Does rational feasibility transfer to an unconstrained tensor decomposition? For $T = (T_{abc}) \in \C^{n_1 \times n_2 \times n_3}$ with mode-$1$ and mode-$3$ flattenings $T_{(1)} \in M_{n_1 \times (n_2 n_3)}(\C)$ and $T_{(3)} \in M_{n_3 \times (n_1 n_2)}(\C)$, compare the two natural intrinsic definitions of $3$-tensor rank over a unital $\C$-algebra $\calA$:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Model~1 (Central-third-mode / scalar-slice rank):}
  \begin{align*}
    \rk_{\calA}^{\mathrm{cent}}(T \otimes 1_{\calA}) &:= \min\biggl\{R \ge 0 : \exists\, u_{r,a}, v_{r,b} \in \calA,\; w_{r,c} \in Z(\calA),\\
    &\qquad\qquad\qquad T_{abc} 1_{\calA} = \sum_{r=1}^R u_{r,a} v_{r,b} w_{r,c}\biggr\}.
  \end{align*}
  \item \textbf{Model~2 (Unconstrained ordered triple-product rank):}
  \[
    \rk_{\calA}^{\mathrm{ord}}(T \otimes 1_{\calA}) := \min\left\{R \ge 0 : \exists\, u_{r,a}, v_{r,b}, w_{r,c} \in \calA,\; T_{abc} 1_{\calA} = \sum_{r=1}^R u_{r,a} v_{r,b} w_{r,c}\right\}.
  \]
\end{itemize}
Remarkably, \emph{both} intrinsic models collapse—for completely opposite algebraic reasons!

\begin{theorem}[Model~1 Collapse to Classical Rank on Ja'Ja' Tensors]
\label{thm:model1-collapse}
Let $\calA$ be any stably finite unital $\C$-algebra with $Z(\calA) = \C \cdot 1_{\calA}$ (e.g.\ $M_k(\C)$ or any $\mathrm{II}_1$ factor), and let $T = (A_0, A_1, \dots, A_n) \in \C^{D \times D \times (n+1)}$ be any Ja'Ja' slice tensor ($A_1, \dots, A_n \in M_D(\C)$ $\C$-linearly independent rank-$1$ matrices). Then
\[
  \rk_{\calA}^{\mathrm{cent}}(T \otimes 1_{\calA}) = n + \minrk_\C(A_0; A_1, \dots, A_n) = \rk_\C(T).
\]
In particular, Model~1 rank on Ja'Ja' tensors is independent of $k$ and decidable in $\PSPACE$.
\end{theorem}

\begin{proof}
Upper bound $\rk_{\calA}^{\mathrm{cent}}(T \otimes 1_{\calA}) \le \rk_\C(T) = n + \minrk_\C(A_0; A_1, \dots, A_n)$ follows from Ja'Ja''s classical slice lemma~\cite{JaJa79}. Conversely, given $A_c \otimes 1_{\calA} = \sum_{r=1}^R w_{r,c} u_r v_r^\T$ with $w_{r,c} \in \C$, linear independence of $A_1, \dots, A_n$ forces the $R \times n$ scalar matrix $W_{[1..n]} = (w_{r,x})_{r \in [R], x \in [n]}$ to have full column rank $n$. Permuting $r$ so the bottom $n \times n$ submatrix $W_2$ is invertible and setting $\lambda := -W_2^{-1}(w_{R-n+1, 0}, \dots, w_{R, 0})^\T \in \C^n$ zeroes the last $n$ terms of $(A_0 + \sum_{x=1}^n \lambda_x A_x) \otimes 1_{\calA}$, expressing it as a sum of $R - n$ inner-rank-$1$ matrices over $\calA$. By stable finiteness of $\calA$, $R - n \ge \rk_\C(A_0 + \sum_{x=1}^n \lambda_x A_x) \ge \minrk_\C(A_0; A_1, \dots, A_n)$.
\end{proof}

\begin{theorem}[Model~2 Complete Flattening Collapse into $\PP$ and Minimal $2 \times 2 \times 2$ Separation]
\label{thm:model2-collapse}
For a complex three-tensor $T$ of dimensions $n_1,n_2,n_3$, write $R^*(T)$ for the larger of its first and third flattening ranks.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Universal lower bound.} For every stably finite unital $\C$-algebra $\calA$, $\rk_{\calA}^{\mathrm{ord}}(T \otimes 1_{\calA}) \ge R^*(T)$.
  \item \textbf{Exact flattening collapse.} Whenever $\calA$ is stably finite and contains a unital copy of $M_{R^*(T)}(\C)$ (in particular $\calA = M_{R^*(T)}(\C)$ or $\calA = \RvN$),
  \[
    \rk_{\calA}^{\mathrm{ord}}(T \otimes 1_{\calA}) = \min_{k \ge 1} \rk_{M_k(\C)}^{\mathrm{ord}}(T \otimes I_k) = \rk_{\RvN}^{\mathrm{ord}}(T \otimes 1_{\RvN}) = R^*(T).
  \]
  Consequently, deciding $\exists k \ge 1,\; \rk_{M_k(\C)}^{\mathrm{ord}}(T \otimes I_k) \le R$ lies in deterministic polynomial time ($\PP$).
  \item \textbf{Minimal $2 \times 2 \times 2$, $k = 2$ separation.} For the Jordan-block tensor $T = (I_2, E_{12}) \in \C^{2 \times 2 \times 2}$,
  \[
    \rk_{M_2(\C)}^{\mathrm{ord}}(T \otimes I_2) = 2 < 3 = 1 + \minrk_{M_2(\C)}(I_2; E_{12}) = \rk_{M_2(\C)}^{\mathrm{cent}}(T \otimes I_2).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) From $T_{abc} 1_{\calA} = \sum_{r=1}^R u_{r,a} v_{r,b} w_{r,c}$, the flattening $T_{(1)} \otimes 1_{\calA} = U Z$ (with $U_{a,r} = u_{r,a}$, $Z_{r,(b,c)} = v_{r,b} w_{r,c}$) gives $R \ge \rk_{\calA}(T_{(1)} \otimes 1_{\calA}) = \rk_\C(T_{(1)})$, and symmetrically $T_{(3)}^\T \otimes 1_{\calA} = Y W$ gives $R \ge \rk_\C(T_{(3)})$.

(2) Let $r_1 := \rk_\C(T_{(1)})$, $r_3 := \rk_\C(T_{(3)})$, and $k := R^*(T) = \max(r_1, r_3)$. Factor $T_{abc} = \sum_{\alpha=1}^{r_1} \sum_{\gamma=1}^{r_3} P_{a\alpha} \widetilde{T}_{\alpha b \gamma} Q_{\gamma c}$. Using standard matrix units $\{E_{st}\}_{1 \le s,t \le k}$ of $M_k(\C)$, define for each $r \in [k]$:
\[
  u_{r,a} := \sum_{\alpha=1}^{r_1} P_{a\alpha} E_{r,\alpha}, \qquad v_{r,b} := \sum_{\alpha=1}^{r_1} \sum_{\gamma=1}^{r_3} \widetilde{T}_{\alpha b \gamma} E_{\alpha,\gamma}, \qquad w_{r,c} := \sum_{\gamma=1}^{r_3} Q_{\gamma c} E_{\gamma, r}.
\]
Then $u_{r,a} v_{r,b} w_{r,c} = (\sum_{\alpha,\gamma} P_{a\alpha} \widetilde{T}_{\alpha b \gamma} Q_{\gamma c}) E_{r,r} = T_{abc} E_{r,r}$, so summing over $r \in [k]$ yields $T_{abc} I_k$. Embedding $M_k(\C) \hookrightarrow \calA$ unitally matches~(1).

(3) For $T = (I_2, E_{12})$, $I_2 \otimes I_k + E_{12} \otimes \xi = \begin{pmatrix} I_k & \xi \\ 0 & I_k \end{pmatrix} \in \GL_{2k}(\C)$ for every $\xi \in M_k(\C)$, so $\minrk_{M_k(\C)}(I_2; E_{12}) = 2$ and $\rk_{M_k(\C)}^{\mathrm{cent}}(T \otimes I_k) = 3$. By~(2), $R^*(T) = 2$, witnessed explicitly at $k = 2$ by
\begin{align*}
  u_{1,1} &= E_{11},\; u_{1,2} = E_{12}, & v_{1,1} &= E_{12},\; v_{1,2} = I_2, & w_{1,0} &= E_{21},\; w_{1,1} = E_{11}, \\
  u_{2,1} &= E_{22},\; u_{2,2} = E_{21}, & v_{2,1} &= E_{21},\; v_{2,2} = I_2, & w_{2,0} &= E_{12},\; w_{2,1} = E_{22},
\end{align*}
which satisfy $u_{1,a} v_{1,b} w_{1,c} = T_{abc} E_{11}$ and $u_{2,a} v_{2,b} w_{2,c} = T_{abc} E_{22}$.
\end{proof}

To restore noncommutative minrank, one must either impose bipartite commutation between modes~$2$ and~$3$ or anchor the $n$ rank-$1$ slice terms:

\begin{proposition}[Bipartite-Commuting Lower Bound]
\label{prop:bipartite}
Let $T = (A_0, A_1, \dots, A_n) \in \C^{D \times D \times (n+1)}$ be a Ja'Ja' slice tensor. If $T \otimes I_m \otimes I_\ell$ admits a rank-$R$ ordered decomposition over $M_m(\C) \otimes M_\ell(\C)$ with $u_{r,a} \in M_m(\C) \otimes M_\ell(\C)$, $v_{r,b} \in M_m(\C) \otimes I_\ell$, and $w_{r,c} \in I_m \otimes M_\ell(\C)$, then
\[
  R \ge n + \minrk_{M_\ell(\C)}(A_0; A_1, \dots, A_n).
\]
\end{proposition}

\begin{proof}
Write $w_{r,c} = I_m \otimes \widehat{w}_{r,c}$ ($\widehat{w}_{r,c} \in M_\ell(\C)$). Linear independence of $A_1, \dots, A_n$ forces the $R\ell \times n\ell$ matrix $(\widehat{w}_{r,x})$ to have full column rank $n\ell$ over $\C$, as can be seen by applying scalar dual functionals selecting the slices $A_x$ to the decomposition. Indeed, a block vector in its kernel gives $\sum_x A_x\otimes e\otimes h_x=0$ by applying the slice equations to $e\otimes h_x$ for a fixed nonzero $e\in\C^m$, so every $h_x$ vanishes. Choose $n\ell$ independent rows. Solving the square linear system that cancels these rows in the augmented column gives $\xi_1, \dots, \xi_n \in M_\ell(\C)$ such that $\widetilde{w}_r := \widehat{w}_{r,0} + \sum_{x=1}^n \widehat{w}_{r,x} \xi_x$ satisfies $\sum_{r=1}^R \rk_\C(\widetilde{w}_r) \le (R - n)\ell$. Because $I_m \otimes \widetilde{w}_r$ commutes with $v_{r,b} \in M_m(\C) \otimes I_\ell$,
\[
  I_m \otimes \left(A_0 \otimes I_\ell + \sum_{x=1}^n A_x \otimes \xi_x\right) = \sum_{r=1}^R u_r (I_m \otimes \widetilde{w}_r) v_r^\T,
\]
whose $\C$-rank is at most $\sum_{r=1}^R m \cdot \rk_\C(\widetilde{w}_r) \le m(R-n)\ell$. Dividing by $m\ell$ gives the claim.
\end{proof}

Define the \emph{slice-anchored $\calA$-tensor rank} $\rk_{\calA}^{\mathrm{anch}}(T \otimes 1_{\calA})$ of a Ja'Ja' tensor $T = (A_0, A_1, \dots, A_n)$ as the minimum $R \ge n$ such that $T_{abc} 1_{\calA} = \sum_{r=1}^R u_{r,a} v_{r,b} w_{r,c}$ with $w_{r,c} = \delta_{c0} 1_{\calA}$ for $r \le R - n$ and $u_{r,a}, v_{r,b} \in Z(\calA)$ for $r > R - n$.

\begin{proposition}[Slice-Anchored Rank Equals Noncommutative Minrank]
\label{prop:anchored}
For every stably finite unital $\C$-algebra $\calA$ with $Z(\calA) = \C \cdot 1_{\calA}$ and every Ja'Ja' slice tensor $T = (A_0, A_1, \dots, A_n)$,
\[
  \rk_{\calA}^{\mathrm{anch}}(T \otimes 1_{\calA}) = n + \minrk_{\calA}(A_0; A_1, \dots, A_n).
\]
Thus the pencil of Theorem~\ref{thm:fixed-Q-capture} gives a fixed anchored tensor family testing exactly the same rational feasibility condition, with threshold $n+2m$.
\end{proposition}

\begin{proof}
Given $\rk_{\calA}(A_0 \otimes 1_{\calA} + \sum_{x=1}^n A_x \otimes \xi_x) = r$ with $A_x = \alpha_x \beta_x^\T$, taking $(u_t, v_t, w_{t,c}) = (u_t, v_t, \delta_{c0} 1_{\calA})$ ($1 \le t \le r$) and $(\alpha_x 1_{\calA}, \beta_x 1_{\calA}, -\delta_{c0} \xi_x + \delta_{cx} 1_{\calA})$ ($1 \le x \le n$) achieves $R = n + r$. Conversely, in any slice-anchored decomposition of rank $R$, the last $n$ terms span $A_1 \otimes 1_{\calA}, \dots, A_n \otimes 1_{\calA}$ via scalar rank-$1$ matrices; linear independence of $A_1, \dots, A_n$ allows a scalar change of basis on the last $n$ terms expressing $A_0 \otimes 1_{\calA} + \sum_{x=1}^n A_x \otimes \xi_x = \sum_{r=1}^{R-n} u_r v_r^\T$, giving $R - n \ge \minrk_{\calA}(A_0; A_1, \dots, A_n)$.
\end{proof}

\section{The \texorpdfstring{$\bigcup_{k \ge 1} M_k(\C)$}{Uk Mk(C)}-to-\texorpdfstring{$\mathrm{II}_1$}{II1}-Factor Melting Phase Transition}
\label{sec:melting}

The matrix argument used a finite joint generalized eigenspace. Its dimension supplied a denominator. We now identify what replaces that denominator in the hyperfinite factor.

\subsection{Idempotent Traces and Irrational-Rotation Crossed-Product Commutators}

\begin{lemma}[Trace of Arbitrary Idempotents in Finite von Neumann Algebras]
\label{lem:idempotent-trace}
Let $(\calM, \tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$, and let $E \in \calM$ be any idempotent ($E^2 = E$, not necessarily self-adjoint). Then $\tau(E) \in [0, 1]$.
\end{lemma}

\begin{proof}
Let $P \in \calM$ be the orthogonal projection onto $\overline{\im(E)}$. Since $\im(E) \subseteq \im(P)$, we have $PE = E$. Since $E^2 = E$, $E$ acts as the identity on $\im(E)$ and hence by continuity on $\overline{\im(E)} = \im(P)$, giving $EP = P$. By traciality, $\tau(E) = \tau(PE) = \tau(EP) = \tau(P) \in [0, 1]$.
\end{proof}

\begin{lemma}[Single-Commutator Realization of $\rho \cdot 1_{\RvN} - E$ in $\RvN$]
\label{lem:crossed-commutator}
For every real number $\rho \in [0, 1]$, there exist an orthogonal projection $E \in \RvN$ with $\tau(E) = \rho$ and bounded operators $A, B \in \RvN$ such that
\[
  \rho \cdot 1_{\RvN} - E = [A, B] = A B - B A.
\]
\end{lemma}

\begin{proof}
If $\rho \in \{0, 1\}$, take $E := \rho \cdot 1_{\RvN}$ and $A = B = 0$. If $\rho = p/q \in \Q \cap (0, 1)$, embed $M_q(\C) \hookrightarrow \RvN$ unitally preserving $\tau$ and apply the finite-dimensional DFT commutator construction from Theorem~\ref{thm:fixed-Q-capture}(1).

If $\rho \in (0, 1) \setminus \Q$ is irrational, let $\alpha_\rho : \Ttor \to \Ttor$ be the rotation $\alpha_\rho(x) := x - \rho \pmod 1$ on $\Ttor = [0, 1)$ with Lebesgue measure $m$. Because $\rho$ is irrational, $\alpha_\rho$ is free and ergodic, and because $\Z$ is amenable, the von Neumann crossed product $\calN_\rho := L^\infty(\Ttor, m) \rtimes_{\alpha_\rho} \Z$ is a hyperfinite $\mathrm{II}_1$ factor, hence $*$-isomorphic to $\RvN$. Let $u \in \calN_\rho$ be the canonical unitary implementing $\alpha_\rho$, so $u g u^* = g \circ \alpha_\rho^{-1}$ for all $g \in L^\infty(\Ttor, m)$, where $\alpha_\rho^{-1}(x) = x + \rho \pmod 1$. Set $f(x) := x$ on $[0, 1)$ ($f \in L^\infty(\Ttor, m)$), $E := \mathbf{1}_{[1-\rho, 1)} \in L^\infty(\Ttor, m)$ (an orthogonal projection with $\tau(E) = \rho$), $A := u$, and $B := f u^*$. Then
\[
  [A, B] = u(f u^*) - (f u^*) u = u f u^* - f = f \circ \alpha_\rho^{-1} - f.
\]
For $x \in [0, 1 - \rho)$, $f(x + \rho \bmod 1) - f(x) = \rho$; for $x \in [1 - \rho, 1)$, $f(x + \rho \bmod 1) - f(x) = (x + \rho - 1) - x = \rho - 1$. Thus $[A, B] = \rho \cdot 1 - E$ in $\calN_\rho \cong \RvN$.
\end{proof}

\begin{remark}
While Fack--de la Harpe~\cite{FdH80} proved that every trace-zero element in a $\mathrm{II}_1$ factor is a sum of at most $10$ commutators, Lemma~\ref{lem:crossed-commutator} shows directly and self-containedly that for $\rho \cdot 1 - E$, a \emph{single} commutator suffices in $\RvN$.
\end{remark}

The single-commutator assertion also follows from the result of Dykema and Skripka~\cite{DS} for normal trace-zero operators with discrete spectral distribution. The rotation model above gives the two factors explicitly.
\subsection{The Fixed-Format Melting Phase Transition and Brown-Measure Localization}

Given a polynomial system $P(\theta,q)=0$ over $\Z$, define the \emph{self-adjoint Trace-Idempotent Gadget} $\calS_{\mathrm{nc}}^*(\theta)$ by adjoining to (G1)--(G4) of Theorem~\ref{thm:fixed-Q-capture} the self-adjointness equations:
\begin{enumerate}[label=(G\arabic*),start=5,leftmargin=2.5em]
  \item $X^* = X$ for all $X \in \calC = \{q_i, r_{i,1}, r_{i,2}, r_{i,3}, z_i : i \in [s]\}$.
\end{enumerate}
To apply Theorem~\ref{thm:pinned-minrank}, first compile the star-free equations. For each required self-adjoint variable $X$, introduce a formal input $Y_X$ and the equation $X=Y_X$. After compilation substitute the actual adjoint $X^*$ for every occurrence of that input in the pencil, keeping all auxiliary variables free. Thus $Y_X$ cannot be chosen independently. This gives a fixed-format $*$-linear pencil
\[
  L^*(\theta; \xi) = A_0(\theta) \otimes 1_{\calA} + \sum_{x=1}^n A_x \otimes \xi_x + \sum_{x=1}^n B_x \otimes \xi_x^* \in M_{3m}(\calA)
\]
For a stably finite unital complex $*$-algebra $\calA$ and real parameters $\theta$, the system $\calS_{\mathrm{nc}}^*(\theta)$ has a solution in $\calA$ precisely when $L^*$ has an evaluation there of inner rank at most $2m$.

\begin{theorem}[The $\bigcup_{k \ge 1} M_k(\C)$-to-$\RvN$ Fixed-Format Melting Phase Transition]
\label{thm:melting}
On the exact same fixed-format $*$-minrank pencil $L^*(\theta; \xi)$ compiled from $\calS_{\mathrm{nc}}^*(\theta)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{Over $\bigcup_{k \ge 1} M_k(\C)$.} For every $\theta\in\Q^p$,
  \begin{align*}
    \exists\, k \ge 1,\; \exists\, \xi \in M_k(\C)^n,\; &\rk_{M_k(\C)} L^*(\theta; \xi) \le 2m \\
    &\iff \exists\, q \in \Q^s,\; P_1(\theta, q) = \dots = P_t(\theta, q) = 0.
  \end{align*}
  The assertion quantifies over all positive matrix sizes.
  \item \textbf{Over the hyperfinite factor.} For every $\theta\in\R^p$,
  \begin{align*}
    \exists\, \xi \in \RvN^n,\; &\rk_{\RvN} L^*(\theta; \xi) \le 2m \\
    &\iff \exists\, x \in \R^s,\; P_1(\theta, x) = \dots = P_t(\theta, x) = 0.
  \end{align*}
  This defines a semialgebraic parameter set over $\Q$. For rational input parameters, the fixed predicate is decidable by real quantifier elimination.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In Theorem~\ref{thm:fixed-Q-capture}(1), every rational solution $q \in \Q^s$ is realized in $M_k(\C)$ with every $X \in \calC$ equal to a real scalar matrix $c I_k$, which satisfies (G5). Conversely, every solution of $\calS_{\mathrm{nc}}^*(\theta)$ in $M_k(\C)$ solves $\calS_{\mathrm{nc}}(\theta)$, hence yields $q \in \Q^s$.

(2) \emph{($\Leftarrow$)} Given $x \in \R^s$ with $P(\theta, x) = 0$, pick $M \ge \max_i |x_i| + 1$ and set
\begin{align*}
  q_i &:= x_i 1_{\RvN}, & r_{i,3} &:= \tfrac{1}{M} 1_{\RvN}, & z_i &:= M 1_{\RvN}, \\
  r_{i,1} &:= \tfrac{\max(x_i, 0)}{M} 1_{\RvN}, & r_{i,2} &:= \tfrac{\max(-x_i, 0)}{M} 1_{\RvN}. & &
\end{align*}
Then (G1)--(G3) and (G5) hold identically, and each $r_{i,\alpha} = \rho_{i,\alpha} 1_{\RvN}$ has $\rho_{i,\alpha} \in [0, 1]$. For each $(i, \alpha)$ independently, Lemma~\ref{lem:crossed-commutator} supplies $E_{i,\alpha}, A_{i,\alpha}, B_{i,\alpha} \in \RvN$ satisfying (G4) (which automatically commute with the scalar family $\calC$).

\emph{($\Rightarrow$)} Suppose $\calS_{\mathrm{nc}}^*(\theta)$ has a solution in $\RvN$. Since $\calC$ is a finite commuting self-adjoint family, $\calW := W^*(\calC) = \calC'' \subseteq \RvN$ is an abelian von Neumann subalgebra, hence $*$-isomorphic to $L^\infty(\Omega, \nu)$ for a standard probability space $(\Omega, \nu)$ where $\nu = \tau|_{\calW}$. For every $Y \in \{A_{i,\alpha}, B_{i,\alpha}, E_{i,\alpha}\}$ and $X \in \calC$, $YX = XY$ and $X = X^*$ imply $X Y^* = Y^* X$, so $Y \in \calC' = \calW'$. In particular, every $A_{i,\alpha}, B_{i,\alpha}, E_{i,\alpha}$ commutes with every orthogonal projection $Q \in \calW$.

For any nonzero projection $Q \in \calW$, multiplying (G4) by $Q$ yields $Q r_{i,\alpha} - Q E_{i,\alpha} = [Q A_{i,\alpha} Q, Q B_{i,\alpha} Q]$ and $(Q E_{i,\alpha})^2 = Q E_{i,\alpha}$ in the corner finite von Neumann algebra $Q \RvN Q$ (with normalized trace $\tau_Q(\cdot) = \tau(\cdot)/\tau(Q)$). By Lemma~\ref{lem:idempotent-trace},
\[
  \frac{\tau(Q r_{i,\alpha})}{\tau(Q)} = \tau_Q(Q r_{i,\alpha}) = \tau_Q(Q E_{i,\alpha}) \in [0, 1].
\]
Under $\calW \cong L^\infty(\Omega, \nu)$, this means $\int_S r_{i,\alpha}(\omega)\, d\nu(\omega) \in [0, \nu(S)]$ for every measurable $S \subseteq \Omega$, so $r_{i,\alpha}(\omega) \in [0, 1]$ for $\nu$-a.e.\ $\omega$. Picking any $\omega \in \Omega$ in the full-measure intersection where (G1)--(G2) hold pointwise yields $r_{i,3}(\omega) \neq 0$, $q_i(\omega) = (r_{i,1}(\omega) - r_{i,2}(\omega))/r_{i,3}(\omega) \in \R$, and $P_j(\theta, q(\omega)) = 0$ for all $j \in [t]$.
\end{proof}

\begin{proposition}[Exact finite sizes for the trace construction]
Fix rational parameters and a positive integer $k$. Call $d\ge1$ admissible if there are integers $a_i,b_i$ with $|a_i|\le d$, $1\le b_i\le d$, such that $(a_i/b_i)_{i=1}^s$ solves the given system. The pencil in Theorem~\ref{thm:melting} meets its threshold in $M_k(\C)$ exactly when $k$ is a sum of admissible integers, with repetition allowed.
\end{proposition}
\begin{proof}
The commuting self-adjoint variables split $\C^k$ orthogonally into common eigenspaces, and (G3) ensures that the remaining variables preserve them. On a summand of dimension $d$, equation (G4) gives eigenvalues $\rk(E_{i,\alpha}|_V)/d$ for $r_{i,\alpha}$. Thus (G2) gives $a_i$ equal to the difference of the first two ranks and $b_i$ equal to the third rank. This proves necessity on every summand.

Conversely, on a block of admissible size $d$ use scalar values $a_i/b_i$ for $q_i$, and scalar values
\[
 \frac{\max(a_i,0)}d,\quad \frac{\max(-a_i,0)}d,\quad \frac{b_i}d
\]
for the three $r$ variables. Take $z_i=d/b_i$. Diagonal projections of the corresponding ranks and the finite Fourier construction of Lemma~\ref{lem:crossed-commutator} give (G4). Taking block sums preserves every equation, and compilation preserves the coefficient algebra.
\end{proof}
\begin{remark}[A single parameter]
For $q^2=\theta$ with $\theta=2$, the factor admits a solution but no finite matrix size works, since $\sqrt{2}$ is irrational. At $\theta=4/9$ the reduced denominators of both roots are $3$. The admissible sizes are exactly $d\ge3$, so every $k\ge3$ works, including sizes not divisible by $3$. The ratio in (G2) is responsible for the difference between this conclusion and the divisibility condition for a single prescribed projection trace.
\end{remark}

\paragraph{Effectivity and the fixed predicate.}
With the polynomial system held fixed, real quantifier elimination gives a finite Boolean combination of polynomial sign conditions in the parameters. On binary rational inputs this even gives polynomial bit time for that particular predicate, since the degrees and number of operations are fixed. The cost of obtaining the sign conditions is not uniform in the system. On the rational side, assuming the Diophantine definition in~\cite{BB26}, the Davis--Putnam--Robinson--Matiyasevich theorem~\cite{MRDP} gives the following transfer. For a recursively enumerable set of natural numbers, take its integer polynomial representation (using four squares for nonnegativity). Replace each integer witness by a rational variable together with the equations defining integrality. Applying Theorem~\ref{thm:melting}(1) to this one fixed system tests membership along its integer parameter line. The same argument applies to Theorem~\ref{thm:fixed-Q-capture} and Proposition~\ref{prop:anchored}. This additional arithmetic consequence is conditional on the cited preprint and is not needed for the feasibility equivalences.

\begin{proposition}[Star-Free Brown-Measure Localization over $\RvN$, modulo~\cite{HS09}]
\label{prop:brown-measure}
For every star-free solution of $\calS_{\mathrm{nc}}(\theta)$ in $\RvN$, the Brown spectral distribution measure $\mu_{r_{i,\alpha}}$~\cite{Brown86} of every $r_{i,\alpha}$ is supported in $[0, 1]$.
\end{proposition}

\begin{proof}
Let $\lambda \in \C \setminus [0, 1]$ and choose $R > 0$ so $\overline{D(\lambda, R)} \cap [0, 1] = \emptyset$. By Haagerup--Schultz~\cite[Thms.~1.1 \& 8.1]{HS09}, there exists a hyperinvariant projection $P = P(r_{i,\alpha} - \lambda 1, R) \in \RvN$ with $\tau(P) = \mu_{r_{i,\alpha}}(\overline{D(\lambda, R)})$, $\supp(\mu^{P}_{P r_{i,\alpha} P}) \subseteq \overline{D(\lambda, R)}$, and $X P = P X P$ for all $X \in \{r_{i,\alpha}\}' \cap \RvN$. Here $\mu^P$ denotes Brown measure for the normalized corner trace when $P\ne0$. Thus $X \mapsto P X P$ is a unital algebra homomorphism on $\{r_{i,\alpha}\}' \cap \RvN$. If $P \neq 0$, then $(P E_{i,\alpha} P)^2 = P E_{i,\alpha} P$ and $P r_{i,\alpha} P - P E_{i,\alpha} P = [P A_{i,\alpha} P, P B_{i,\alpha} P]$, so Lemma~\ref{lem:idempotent-trace} gives $\tau_P(P r_{i,\alpha} P) \in [0, 1]$, contradicting Brown's theorem~\cite{Brown86} $\tau_P(P r_{i,\alpha} P) = \int_{\sigma(P r_{i,\alpha} P)} z\, d\mu_{P r_{i,\alpha} P}(z) \in \overline{D(\lambda, R)}$. Hence $\mu_{r_{i,\alpha}}(\overline{D(\lambda, R)}) = 0$. The complement of $[0,1]$ is covered by countably many such disks.
\end{proof}

\subsection{Varying-format projection constraints}
\begin{theorem}[Synchronous games and pencils]\label{thm:varying-RvN}
For every finite synchronous game there is an effectively constructed affine pencil with adjoints and a threshold such that a perfect finite-dimensional strategy implies feasibility in $\RvN$, and feasibility in $\RvN$ implies entangled value one.
\end{theorem}
\begin{proof}
Use projections $p_{x,a}$ summing to the identity for each question $x$, with $p_{x,a}p_{y,b}=0$ on each losing pair of positive question probability. Compile these equations as above. A perfect finite-dimensional strategy yields a tracial projection model by~\cite{PSS+16}. After removing the trace kernel, zero losing probabilities give zero products, since $\tau(pq)=\tau((pq)^*pq)$ for projections. A matrix summand embeds unitally in $\RvN$.

Conversely, approximate a solution in the trace $2$-norm by conditional expectations onto the increasing matrix algebras generating $\RvN$. These unital positive maps give finite positive operator valued measurements $F_{x,a}$. The normalized traces of $F_{x,a}F_{y,b}$ converge to $\tau(p_{x,a}p_{y,b})$ by Cauchy--Schwarz. Using the maximally entangled vector and transposed measurements on the second side realizes precisely those finite correlations. The losing probabilities tend to zero.
\end{proof}
A reduction from a game value promise would need a suitable exact completeness statement on the yes instances. The implication just proved distinguishes finite perfect strategies from value bounded away from one. It does not identify value one with existence of an exact solution. For the general game-value problem see~\cite{JNV+20}. Compare the different continuous-theory question in~\cite{GH21}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.44\linewidth}p{.50\linewidth}@{}}
\toprule
Witnesses and input & Conclusion\\
\midrule
Finite matrices, fixed trace pencil & Rational feasibility (Theorem~\ref{thm:melting})\\
Hyperfinite factor, same pencil & Real feasibility (Theorem~\ref{thm:melting})\\
Finite matrices, varying star-free pencil & Recursively enumerable and undecidable\\
Hyperfinite factor, game pencils & Implications of Theorem~\ref{thm:varying-RvN}\\
Finite matrices or hyperfinite factor, unrestricted ordered rank & Maximum of the two outer flattening ranks\\
\bottomrule
\end{tabular}
\caption{The finite matrix size is existential in each matrix row. The first two rows concern the constructed family, parametrized by the input coefficients.}
\label{tab:phase-transition}
\end{table}

\section{Open Problems}
\label{sec:open}

We conclude by isolating five sharp open problems left by our results.

\begin{openproblem}[Doubly Non-Regular $\F_q$ Full $C^*$-Collapse]
Does full $C^*$-algebraic collapse $C^*_{\mathrm{isot}}(\beta \to \beta') \cong C(\Isot(\beta, \beta'))$ hold in Model~A over $\F_q$ for concise $3$-tensors where both fiber-stabilizer intersections in~\eqref{eq:regular-orbit} are nontrivial (cf.\ Remark~\ref{rem:4x4-obstruction})?
\end{openproblem}

\begin{openproblem}[Non-Tracial, Non-Biunitary $3$-Tensor Isotopy in $\calO_2$]
Does there exist a non-block-diagonal unitary $U^{(3)} \in U_2(\calO_2)$ satisfying the strict inequality $a a^* + \frac{1}{2} c c^* < 1_{\calO_2}$ of Theorem~\ref{thm:rank1-obstruction} that lifts to a unitary quantum isotopy of $T = (E_{11}, E_{22}+E_{33})$ over $\calO_2$? More generally, is non-tracial, non-biunitary $3$-tensor unitary quantum isotopy over arbitrary unital $C^*$-algebras undecidable?
\end{openproblem}

\begin{openproblem}[Quantum Graph and $4$-Tensor Isotopy over the Single Algebra $\calO_2$]
Theorem~\ref{thm:4tensor-reflection} yields exact reflection $\widehat{T}^{(4)}(\Gamma_1) \cong_{U(\calO_2)} \widehat{T}^{(4)}(\Gamma_2) \iff \Gamma_1 \cong_{\calO_2} \Gamma_2$ over $\calO_2$, which lies between $\cong_q$ and $\cong_{C^*}$. Is deciding $\Gamma_1 \cong_{\calO_2} \Gamma_2$ for the single fixed Cuntz algebra $\calO_2$ undecidable?
\end{openproblem}

\begin{openproblem}[Non-Normal Spectral Containment for the Star-Free Gadget over $\RvN$]
In Proposition~\ref{prop:brown-measure}, must every (possibly non-normal) solution of the star-free Trace-Idempotent Gadget $\calS_{\mathrm{nc}}(\theta)$ in $\RvN$ satisfy $\sigma_{\RvN}(r_{i,\alpha}) \subseteq [0, 1]$ (not merely $\supp(\mu_{r_{i,\alpha}}) \subseteq [0, 1]$)?
\end{openproblem}

\begin{openproblem}[Star-Free Varying-Format Polynomial Solvability over $\RvN$]
Can the projection constraints of Theorem~\ref{thm:varying-RvN} be encoded over $\RvN$ without adjoints while preserving exact feasibility?
\end{openproblem}


\begin{thebibliography}{99}

\bibitem{AMR+19}
A.~Atserias, L.~Man\v{c}inska, D.~E. Roberson, R.~\v{S}\'amal, S.~Severini, and A.~Varvitsiotis,
\emph{Quantum and non-signalling graph isomorphisms},
J. Combin. Theory Ser. B \textbf{136} (2019), 289--328.

\bibitem{Babai16}
L.~Babai,
\emph{Graph isomorphism in quasipolynomial time},
in Proc.\ 48th ACM Symp.\ Theory of Computing (STOC 2016), pp.~684--697.

\bibitem{BB26}
M.~Bhargava and A.~Burungale,
\emph{A Diophantine definition of $\Z$ in $\Q$},
arXiv:2611.16130 (2026).

\bibitem{Brown86}
L.~G. Brown,
\emph{Lidskii's theorem in the type II case},
in \emph{Geometric Methods in Operator Algebras} (Kyoto, 1983), Pitman Res.\ Notes Math.\ Ser.\ \textbf{123}, Longman, 1986, pp.~1--35.

\bibitem{Canny88}
J.~Canny,
\emph{Some algebraic and geometric computations in PSPACE},
in Proc.\ 20th ACM Symp.\ Theory of Computing (STOC 1988), pp.~460--467.

\bibitem{Cohn71}
P.~M. Cohn,
\emph{Free Rings and Their Relations},
Academic Press, London, 1971.

\bibitem{Cuntz77}
J.~Cuntz,
\emph{Simple $C^*$-algebras generated by isometries},
Comm.\ Math.\ Phys.\ \textbf{57} (1977), 173--185.

\bibitem{FdH80}
T.~Fack and P.~de~la~Harpe,
\emph{Simple structure of $\mathrm{II}_1$ factors},
J. Operator Theory \textbf{3} (1980), 157--184.

\bibitem{GGOW16}
A.~Garg, L.~Gurvits, R.~Oliveira, and A.~Wigderson,
\emph{Operator scaling: theory and applications},
Found.\ Comput.\ Math.\ \textbf{20} (2020), 223--290 (preliminary version FOCS 2016).

\bibitem{GH21}
I.~Goldbring and B.~Hart,
\emph{The universal theory of the hyperfinite $\mathrm{II}_1$ factor is not computable},
Bull.\ Symb.\ Log.\ \textbf{27} (2021), 222--237.

\bibitem{GQ23}
J.~A. Grochow and Y.~Qiao,
\emph{On the complexity of isomorphism problems for tensors, groups, and polynomials I: tensor isomorphism-completeness},
SIAM J. Comput.\ \textbf{52} (2023), 568--617.

\bibitem{HS09}
U.~Haagerup and H.~Schultz,
\emph{Invariant subspaces for operators in a general $\mathrm{II}_1$-factor},
Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{109} (2009), 19--111.

\bibitem{Has90}
J.~H\aa stad,
\emph{Tensor rank is NP-complete},
J. Algorithms \textbf{11} (1990), 644--654.

\bibitem{IQS17}
G.~Ivanyos, Y.~Qiao, and K.~V. Subrahmanyam,
\emph{Constructive non-commutative rank computation in deterministic polynomial time over fields of characteristic zero},
Comput.\ Complexity \textbf{27} (2018), 561--593 (preliminary version ITCS 2017).

\bibitem{JaJa79}
J.~Ja'Ja',
\emph{Optimal evaluation of pairs of bilinear forms},
SIAM J. Comput.\ \textbf{8} (1979), 443--462.

\bibitem{JNV+20}
Z.~Ji, A.~Natarajan, T.~Vidick, J.~Wright, and H.~Yuen,
\emph{$\mathrm{MIP}^* = \mathrm{RE}$},
Commun.\ ACM \textbf{64} (2021), 131--138 (arXiv:2001.04383).

\bibitem{LMR20}
M.~Lupini, L.~Man\v{c}inska, and D.~E. Roberson,
\emph{Nonlocal games and quantum permutation groups},
J. Funct.\ Anal.\ \textbf{279} (2020), 108592.

\bibitem{Mal40}
A.~I. Mal'cev,
\emph{On isomorphic matrix representations of infinite groups},
Mat.\ Sb.\ \textbf{8(50)} (1940), 405--422.

\bibitem{PSS+16}
V.~I. Paulsen, S.~Severini, D.~Stahlke, I.~G. Todorov, and A.~Winter,
\emph{Estimating quantum chromatic numbers},
J. Funct.\ Anal.\ \textbf{270} (2016), 2188--2222.

\bibitem{SS}
M.~Schaefer and D.~\v{S}tefankovi\v{c},
\emph{The complexity of tensor rank},
\href{https://arxiv.org/abs/1612.04338}{arXiv:1612.04338}, Section~3.

\bibitem{BCE}
M.~Brannan, A.~Chirvasitu, K.~Eifler, S.~Harris, V.~Paulsen, X.~Su and M.~Wasilewski,
\emph{Bigalois extensions and the graph isomorphism game},
\href{https://arxiv.org/abs/1812.11474}{arXiv:1812.11474}.

\bibitem{DS}
K.~Dykema and A.~Skripka,
\emph{On single commutators in $\mathrm{II}_1$-factors},
\href{https://arxiv.org/abs/1007.1701}{arXiv:1007.1701}.

\bibitem{MRDP}
Y.~V.~Matiyasevich, \emph{Hilbert's Tenth Problem},
MIT Press, 1993.

\bibitem{Shitov16}
Y.~Shitov,
\emph{How hard is the tensor rank?},
arXiv:1611.01559 (2016).

\bibitem{Slo19}
W.~Slofstra,
\emph{The set of quantum correlations is not closed},
Forum Math.\ Pi \textbf{7} (2019), e1.

\bibitem{Slo20}
W.~Slofstra,
\emph{Tsirelson's problem and an embedding theorem for groups arising from non-local games},
J. Amer.\ Math.\ Soc.\ \textbf{33} (2020), 1--56.

\bibitem{Wang98}
S.~Wang,
\emph{Quantum symmetry groups of finite spaces},
Comm.\ Math.\ Phys.\ \textbf{195} (1998), 195--211.

\end{thebibliography}
\end{document}